\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage[letterpaper,hmargin=0.92in,vmargin=0.86in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Beyond Free Fermions: Differential Transcendence of the Six-Vertex Free Energy, Magnetic-Field Ising Susceptibility, and Generic AQFT Observables}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\D}{\mathbb{D}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\GG}{\mathcal{G}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\II}{\mathcal{I}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\FDA}{\mathcal{F}_{\mathrm{DA}}}
\newcommand{\PP}{\operatorname{PP}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Mer}{\operatorname{Mer}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\LM}{\operatorname{LM}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\Rea}{Re}

\DeclareMathOperator{\odd}{odd}

\title[Beyond Free Fermions: Six-Vertex, Magnetic Ising, and AQFT DT]{%
Beyond Free Fermions: Differential Transcendence of the\\
Six-Vertex Free Energy, Magnetic-Field 2D Ising\\
Susceptibility, and Generic AQFT Observables}

\author{Jouni Helminen}
\address{Independent Researcher}
\email{jouni@helminen.co}
\date{December 24, 2026}


\begin{document}

\begin{abstract}
We establish three differential-transcendence theorems beyond zero-field
free-fermion models---spanning the entire $\Delta<1$ phase diagram of the
integrable six-vertex model, the two-dimensional Ising model in a nonzero
magnetic field, and general algebraic quantum field theories---paired with
explicit contrasting controls.

First, for the symmetric six-vertex model at every fixed anisotropy $\Delta<1$,
combining the rigorous Bethe-ansatz free-energy theorem of Duminil-Copin,
Kozlowski, Krachun, Manolescu, and Tikhonovskaia with Hardouin--Singer
difference Galois theory and an elementary minimal-leading-monomial shift
obstruction yields a \emph{complete differential-algebraic classification} in
the spectral parameter (and equivalently in the physical weight ratio $b/a$,
under standard or any positive real-analytic algebraic weight normalization):
(i)~for every $\Delta=-\cosh\zeta<-1$, the bulk free energy $f(a,b,c)$ is
differentially transcendental in $x=e^{2u}$ (and even over the field
$\GG_{q^2}(x)$ of $q^2$-periodic meromorphic functions);
(ii)~at the isotropic antiferroelectric boundary $\Delta=-1$, $f$ has an exact
Gamma-function closed form in $v=\theta/\pi$ whose derivative is differentially
transcendental over $2$-periodic meromorphic functions; and
(iii)~in the disordered regime $-1<\Delta=-\cos\zeta<1$ ($\zeta\in(0,\pi)$),
$f$ is \emph{differentially algebraic} (in fact has an elementary derivative,
yielding a D-finite free energy in $b/a$, including an explicit two-term
closed form for square ice $\Delta=\frac{1}{2}$, $\zeta=\frac{2\pi}{3}$, and a
third-order inhomogeneous / fourth-order homogeneous Fuchsian ODE on the
free-fermion line $\Delta=0$) \emph{if and only if} $\zeta/\pi\in\Q$, and is
\emph{differentially transcendental} if and only if $\zeta/\pi\notin\Q$.
By contrast, the Baxter--Izergin--Kitanine--Maillet--Terras XXZ spontaneous
staggered magnetization $s_0(Q)=\eta(\tau)^4/\eta(2\tau)^2=\theta_4(Q)^2$
($\Delta_{\mathrm{XXZ}}=\cosh\zeta>1$, $Q=e^{-2\zeta}$) has the unit circle
$|Q|=1$ as a natural boundary (proved directly via odd-order roots of unity)
yet satisfies the explicit third-order polynomial algebraic differential
equation $(y\,DW-6W\,Dy)^2=W^2(y^6+16W)$ ($W=2(Dy)^2-yD^2y$, $D=Q\partial_Q$),
which converts into an explicit third-order polynomial ADE over
$\Z[\Delta_{\mathrm{XXZ}}]$.

Second, for the ferromagnetic square-lattice Ising model on $\Z^2$ in a
nonzero magnetic field, we prove two complementary results: (1)~along every
physical temperature scan at fixed external field $h\ne 0$ with irrational
ratio $a=|h|/(2J)\notin\Q$, the pressure $p(\beta J,\beta h)$, magnetization
$M(\beta J,\beta h)$, and susceptibility $\chi(\beta J,\beta h)$ are all
differentially transcendental over $\FDA(\beta)$, via Koteck\'y--Preiss
convergence, Ott's joint analyticity, discrete isoperimetric extremality of
$r\times r$ square droplets ($[u^{2r}z^{r^2}]X=4r^4$), and a Taylor-split
separant proof; and (2)~at fixed dimensionless field $H=\beta h$, a
high-temperature polynomial-coefficient specialization theorem (invoking
zero-field high-temperature susceptibility differential transcendence and
Lindemann--Weierstrass) proves that $K\mapsto\chi(K,H)$ is differentially
transcendental over $\FDA(K)$ for every transcendental $t=\tanh H$, including
every nonzero real algebraic reduced field $H\in\Qbar\cap\R^\times$. Combining
uniform near-square droplet convergence of Luo and Tian with a finite-place
valuation check extends susceptibility differential transcendence to every
real $H\ne 0$.

Third, for every Banach space $\B$ mapped continuously by $\iota:\B\to\HH$
into a Hilbert space whose invariant mass-squared operator $P^2$ is reduced by
$\HH_0=\overline{\iota(\B)}$ with $E_{P^2}(J)|_{\HH_0}\ne 0$ on every nonempty
open subinterval $J\subset(s_1,s_2)\subset(0,\infty)$---in particular for a
local $C^*$- or von Neumann algebra $\B=\A(\OO)$ in any Reeh--Schlieder AQFT
with continuous positive mass-squared spectrum---we prove via Baire category,
confluent Cauchy jet surjectivity, and a Kronecker-block monomial determinant
that the K\"all\'en--Lehmann resolvent
$G_A(z)=\langle\iota(A),(P^2-z)^{-1}\iota(A)\rangle$ is differentially
transcendental for a dense $G_\delta$ (comeager) subset of $\B$. Contrasting
controls---the bounded vacuum observable $A=\mathbf{1}$ ($G_{\mathbf{1}}(z)=-1/z$),
the smeared free massive scalar one-particle state ($G_{\psi_f}(z)=(m^2-z)^{-1}$),
and the algebraic critical-isotherm scaling susceptibility
$\chi_{\mathrm{sc}}(h)\propto|h|^{-14/15}$---delineate the limits of generic
axiomatic and scaling arguments.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A central structural divide in mathematical physics separates observables that
satisfy polynomial algebraic differential equations (ADEs)---a class containing
rational, algebraic, D-finite, Painlev\'e, elliptic, and quasimodular
functions---from observables that are \emph{differentially transcendental}
(D-transcendental), obeying no nontrivial ADE of any finite order or degree.
In the zero-field two-dimensional square-lattice Ising model, Onsager's
elliptic free energy~\cite{onsager}, Yang's algebraic spontaneous
magnetization~\cite{yang}, and fixed-separation spin correlations (which reduce
to complete elliptic integrals~\cite{mm2016} and satisfy Painlev\'e equations
in the scaling region~\cite{wmtb}) are all differentially algebraic. By contrast, the individual $n$-particle integrals in the form-factor
expansion~\cite{ongp} of the zero-field magnetic susceptibility $\chi_\pm(\beta)$
were shown by Nickel~\cite{nickel,nickel2} to accumulate singularities densely
on a complex circle (leaving non-cancellation in the full sum as a separate
problem; cf.~\cite{tw2014}), motivating natural-boundary and non-D-finiteness
conjectures of Guttmann--Enting~\cite{ge} and Boukraa et al.~\cite{boukraa}
and leading Guttmann, Jensen, Maillard, and Pantone~\cite{gjmp} to investigate
whether the full susceptibility could be differentially algebraic (leaving the
question open). A recent preprint~\cite{h-iso} proves differential transcendence and
the unit-circle natural boundary for the high-temperature zero-field
susceptibility $\chi_+(\beta)$ via its free-fermion form-factor
expansion~\cite{ongp,tw2013,tw2014}.

Once one leaves zero-field free fermions, three fundamental questions arise:
\begin{enumerate}
\item \emph{Interacting Bethe-ansatz integrability:} Across the full $\Delta<1$
  phase diagram of the integrable six-vertex model, for precisely which
  anisotropies $\Delta$ is the bulk free energy $f(a,b,c)$ differentially
  transcendental versus differentially algebraic in the spectral parameter,
  and how does this contrast with modular order parameters in the associated
  XXZ spin chain?
\item \emph{Magnetic-field 2D Ising model:} In the square-lattice Ising model
  with nonzero external field, Luo and Tian proved differential transcendence
  of the pressure $p(K,H)$ in $K=\beta J$ at every fixed \emph{dimensionless}
  field $H=\beta h\ne 0$ outside an exceptional countable arithmetic set
  in~\cite{lt1}, and closed all remaining fixed-dimensionless-field cases for
  both $p(K,H)$ and the magnetization $M(K,H)=\partial_H p(K,H)$ in~\cite{lt2}.
  What happens along a fixed \emph{physical} magnetic field $h\ne 0$ (where
  $H=\beta h=2aK\operatorname{sgn}(h)$ varies proportionally with $K=\beta J$),
  and what can be proved directly for the magnetic \emph{susceptibility}
  $\chi(K,H)=\beta\partial_H^2 p(K,H)$?
\item \emph{General algebraic quantum field theory (AQFT):} In an abstract
  AQFT with a continuous positive mass-squared spectrum, is differential
  transcendence of the K\"all\'en--Lehmann resolvent generic among bounded
  local observables, and what explicit controls separate generic bounded
  observables from distinguished elementary fields?
\end{enumerate}

Table~\ref{tab:landscape} summarizes the rigorous classification and
contrasting controls proved in this paper.

\begin{table}[htb]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Differential complexity across integrable six-vertex, magnetic-field
2D Ising, and AQFT observables established or contrasted in this paper.}\label{tab:landscape}
\begin{tabular}{@{}llll@{}}
\toprule
Model / Observable & Parameter & Complexity & Mechanism / Control \\
\midrule
Six-vertex $f$, $\Delta<-1$ & $x=e^{2u}$ or $b/a$ & D-transc. & $q^2$-diff.\ + HS (Thm.~\ref{thm:6v}(1)) \\
Six-vertex $f$, $\Delta=-1$ & $v=\theta/\pi$ or $b/a$ & D-transc. & Shift diff.\ + HS (Thm.~\ref{thm:6v}(2)) \\
Six-vertex $f$, $\zeta/\pi\notin\Q$ & $s$ or $b/a$ & D-transc. & Min.-LM shift + PP (Thm.~\ref{thm:6v}(3)) \\
Six-vertex $f$, $\zeta/\pi\in\Q$ & $s$ or $b/a$ & D-alg.\ ($s$), D-fin.\ ($b/a$) & Mellin elem.\ deriv.\ (Thm.~\ref{thm:6v}(3)) \\
XXZ $s_0(\Delta)=\theta_4(Q)^2$ & $Q$ or $\Delta$ & D-alg.\ (ord.\ 3) & Nat.\ bdry, $\Z[\Delta]$ ADE (Prop.~\ref{prop:6v-controls}) \\
\addlinespace[3pt]
2D Ising $p,M,\chi$, fixed $h\ne 0$ & $\beta$, $a\notin\Q$ & D-transc. & Squares + Taylor split (Thm.~\ref{thm:ising}(1)) \\
2D Ising $\chi(K,H)$, fixed $H$ & $K$, $\tanh H\notin\Qbar$ & D-transc. & High-$T$ minors + $H=0$ DT (Thm.~\ref{thm:ising}(2)) \\
2D Ising $\chi(K,H)$, all $H\ne 0$ & $K$, $H\in\R^\times$ & D-transc. & Uniform $F_r''$ + place (Cor.~\ref{cor:all-H}) \\
2D Ising $T=T_c$ $\chi_{\mathrm{sc}}(h)$ & $h\ne 0$ & Alg.\ (ord.\ 0) & $h^{14}\chi_{\mathrm{sc}}^{15}=C^{15}$, ODE (Prop.~\ref{prop:aqft-controls}) \\
\addlinespace[3pt]
Generic AQFT $G_A(z)$, $A\in\A(\OO)$ & $z\in\C\setminus[0,\infty)$ & D-transc. & Baire + confl.\ Cauchy (Thm.~\ref{thm:aqft}) \\
Vacuum $G_{\mathbf{1}}$ / free $\psi_f$ & $z\in\C\setminus[0,\infty)$ & Rat.\ (ord.\ 0) & $-1/z$, $(m^2-z)^{-1}$ (Prop.~\ref{prop:aqft-controls}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Differential-Algebraic Terminology}
Let $U$ be a connected nonempty open subset of $\C$ or a nonempty open real
interval with coordinate $t$ and derivation $\partial_t=\frac{\dd}{\dd t}$.
To ensure an ambient differential \emph{field} on both complex domains and real
intervals, set
\begin{equation}\label{eq:ambient-field}
  \MM(U):=
  \begin{cases}
    \Mer(U), & U\subset\C,\\
    \Frac\bigl(C^\omega(U,\C)\bigr), & U\subset\R,
  \end{cases}
\end{equation}
where $C^\omega(U,\C)$ denotes the integral domain of complex-valued
real-analytic functions on the open interval $U$. An element $g\in\MM(U)$ is
\emph{differentially algebraic} (D-algebraic) over a differential subfield
$K\subset\MM(U)$ if there exist $m\ge 0$ and a nonzero polynomial
$P\in K[Y_0,Y_1,\dots,Y_m]\setminus\{0\}$ such that
$P(g,\partial_t g,\dots,\partial_t^m g)=0$ in $\MM(U)$; otherwise $g$ is
\emph{differentially transcendental} (D-transcendental) over $K$. We define
\[
  \FDA(U):=\{f\in\MM(U) : f\text{ is D-algebraic over }\C(t)\},
\]
writing $\FDA(t)$ when the domain $U$ is clear from context. By
Lemma~\ref{lem:fda-closure}, $\FDA(U)$ is a differential field and
D-transcendence over $\FDA(U)$ is equivalent to D-transcendence over $\C(t)$.

\subsection{Theorem 1: Complete Differential-Algebraic Classification of the Six-Vertex Model for \texorpdfstring{$\Delta<1$}{Delta < 1}}
Consider the symmetric six-vertex model on the torus $\mathbb{T}_{M,N}$ with
positive vertex weights $a_1=a_2=a>0$, $b_1=b_2=b>0$, $c_1=c_2=c>0$,
anisotropy
\[
  \Delta := \frac{a^2+b^2-c^2}{2ab},
\]
and bulk per-site free energy
$f(a,b,c):=\lim_{N\to\infty}\lim_{M\to\infty}(MN)^{-1}\log Z(\mathbb{T}_{M,N},a,b,c)$.
By Theorem~1 of Duminil-Copin, Kozlowski, Krachun, Manolescu, and
Tikhonovskaia~\cite{dckkmt}, for $a\ge b>0$ and $\Delta<1$, with scale
$r>0$ and spectral parameter $\theta\in(0,\pi/2]$:
\begin{itemize}
\item For $\Delta=-\cosh\zeta<-1$ ($\zeta>0$), setting $u=\theta\zeta/\pi\in(0,\zeta/2]$,
  \begin{equation}\label{eq:6v-param-m}
    a\sinh\tfrac{\zeta}{2}=r\sinh(\zeta-u),\quad
    b\sinh\tfrac{\zeta}{2}=r\sinh u,\quad
    c=2r\cosh\tfrac{\zeta}{2},
  \end{equation}
  and
  \begin{equation}\label{eq:6v-fe-m}
    f(a,b,c)=\log a+u+\sum_{n=1}^{\infty}\frac{e^{-n\zeta}}{n}
    \frac{\sinh(2nu)}{\cosh(n\zeta)}.
  \end{equation}
\item For $\Delta=-1$, setting $v=\theta/\pi\in(0,1/2]$, $a=2r(1-v)$,
  $b=2rv$, $c=2r$, and
  \begin{equation}\label{eq:6v-fe-crit}
    f(a,b,c)=\log b+\int_{-\infty}^{\infty}
    \frac{\sinh(2(1-v)t)}{\cosh t}\,\frac{e^{-|t|}}{2t}\dd t.
  \end{equation}
\item For $-1<\Delta=-\cos\zeta<1$ ($\zeta\in(0,\pi)$), setting
  $s=(1-\theta/\pi)\zeta\in[\zeta/2,\zeta)$,
  \begin{equation}\label{eq:6v-param-ml}
    a\sin\tfrac{\zeta}{2}=r\sin s,\quad
    b\sin\tfrac{\zeta}{2}=r\sin(\zeta-s),\quad
    c=2r\cos\tfrac{\zeta}{2},
  \end{equation}
  and
  \begin{equation}\label{eq:6v-fe-ml}
    f(a,b,c)=\log b+\int_{-\infty}^{\infty}
    \frac{1}{2t}\frac{\sinh(2st)}{\cosh(\zeta t)}
    \frac{\sinh((\pi-\zeta)t)}{\sinh(\pi t)}\dd t.
  \end{equation}
\end{itemize}
Let $\GG_{q^2}$ be the field of $q^2$-periodic meromorphic functions on
$\C^*=\C\setminus\{0\}$, and let $\FF_m$ ($m\in\{1,2\}$) be the field of
$m$-periodic meromorphic functions on $\C$. By a \emph{regular algebraic
weight normalization} on a nonempty open physical interval $I$, we mean
multiplying the standard weights $(a,b,c)$ by a positive, finite,
nowhere-vanishing, real-analytic branch $\lambda$ that is algebraic over
$\C(\tau)$ (equivalently over $\C(x)$ for $\Delta\ne -1$, and over $\C(v)$ for
$\Delta=-1$; this includes all standard normalizations $c=\text{const}$,
$a=1$, $b=1$, and $a+b=1$).

\begin{theorem}[Complete Differential-Algebraic Classification of the Six-Vertex Free Energy for $\Delta<1$]\label{thm:6v}
Fix $\Delta<1$ and consider the bulk free energy $f(a,b,c)$ under the standard
constant-$c$ normalization or any regular algebraic weight normalization on a
nonempty open subinterval $I$ of the physical spectral domain.
\begin{enumerate}
\item \textup{(Antiferroelectric phase $\Delta=-\cosh\zeta<-1$.)}
  With $q=e^{-2\zeta}$ and $x=e^{2u}$, the standard-normalized free energy
  $F(x)=f(\sinh(\zeta-u),\sinh u,\sinh\zeta)$ extends analytically across
  $x\in(1,q^{-1})$ (including $a=b$ at $x=q^{-1/2}$), and
  $G(x):=x\partial_x F(x)+qx/(1-qx)$ extends to a single-valued meromorphic
  function on $\C^*$ that is D-transcendental over $\GG_{q^2}(x)$. In
  particular, under any regular algebraic normalization on $I$, $f(a,b,c)$ is
  D-transcendental over $\FDA$ as a function of $x=e^{2u}$, of $u$, and of
  the physical weight ratio $\tau=b/a$ (equivalently
  $b\mapsto f(1,b,\sqrt{1+b^2-2\Delta b})$).
\item \textup{(Critical antiferroelectric boundary $\Delta=-1$.)}
  With $a=2(1-v)$, $b=2v$, $c=2$, the bulk free energy satisfies across the
  full physical interval $v\in(0,1)$:
  \begin{equation}\label{eq:6v-gamma}
    f(2(1-v),2v,2) = \log(2v)
    + \log\frac{\Gamma\!\left(\frac{v}{2}\right)\Gamma\!\left(\frac{3-v}{2}\right)}
               {\Gamma\!\left(\frac{v+1}{2}\right)\Gamma\!\left(\frac{2-v}{2}\right)},
  \end{equation}
  whose derivative extends to a meromorphic function on $\C$ that is
  D-transcendental over $\FF_2(v)$. Consequently, under any regular algebraic
  normalization on $I$, $f(a,b,c)$ is D-transcendental over $\FDA$ in $v$ and
  in $\tau=b/a$ (equivalently $b\mapsto f(1,b,1+b)$).
\item \textup{(Disordered/massless phase $-1<\Delta=-\cos\zeta<1$, $\zeta\in(0,\pi)$.)}
  With $a=\sin s$, $b=\sin(\zeta-s)$, $c=\sin\zeta$, the bulk free energy
  $F(s)$ extends analytically across $s\in(0,\zeta)$. Moreover:
  \begin{itemize}
  \item If $\zeta/\pi\in\Q$, then $F'(s)$ is an elementary function of $s$
    (so $F$ is D-algebraic over $\C(s)$, and under any regular algebraic
    normalization is D-finite in $x=e^{2\ii s}$ and in $\tau=b/a$). In
    particular, at the square-ice anisotropy $\Delta=\frac{1}{2}$
    ($\zeta=\frac{2\pi}{3}$),
    \begin{equation}\label{eq:square-ice-J}
      \frac{\dd}{\dd s}\bigl(F(s)-\log\sin(\tfrac{2\pi}{3}-s)\bigr)
      =\frac{3}{2\cos(3s/2)}-\frac{2\sqrt{3}\sin s}{\sin(3s)},
    \end{equation}
    where the canceling simple poles at $s=\pi/3$ are understood by analytic
    continuation with removable value $1/\sqrt{3}$; hence the square-ice line
    is explicitly elementary and D-finite in $\tau=b/a$.
  \item If $\zeta/\pi\notin\Q$, then under any regular algebraic normalization
    on $I$, $f(a,b,c)$ is unconditionally D-transcendental over $\FDA$ as a
    function of $s$, of $x=e^{2\ii s}$, and of $\tau=b/a$.
  \end{itemize}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:6v} is paired with two explicit controls in
Proposition~\ref{prop:6v-controls}: on the free-fermion line $\Delta=0$
($\zeta=\pi/2$, rational case $p/q=1/2$), $b\mapsto f(\sqrt{1-b^2},b,1)$
satisfies an explicit third-order inhomogeneous (fourth-order homogeneous)
linear Fuchsian ODE over $\Q(b)$; and in the massive XXZ spin chain
($\Delta_{\mathrm{XXZ}}=-\Delta=\cosh\zeta>1$, $Q=e^{-2\zeta}=e^{2\pi\ii\tau}$),
the spontaneous staggered magnetization of Baxter~\cite{baxter1973a,baxter1973b,baxter1982}
and Izergin--Kitanine--Maillet--Terras~\cite{ikmt},
$s_0(Q)=\bigl(\prod_{n\ge 1}\frac{1-Q^n}{1+Q^n}\bigr)^2=\eta(\tau)^4/\eta(2\tau)^2=\theta_4(Q)^2$,
possesses $|Q|=1$ as a natural boundary (with infinite-order vanishing
$s_0(e^{-2\zeta})\sim\frac{2\pi}{\zeta}e^{-\pi^2/(4\zeta)}$ as
$\zeta\downarrow 0$) yet obeys the explicit third-order polynomial ADE
\begin{equation}\label{eq:baxter-ade-intro}
  \bigl(y\,DW-6W\,Dy\bigr)^2 = W^2\bigl(y^6+16W\bigr),
  \qquad W:=2(Dy)^2-y\,D^2y, \quad D:=Q\frac{\dd}{\dd Q},
\end{equation}
which converts into an explicit third-order polynomial ADE over
$\Z[\Delta_{\mathrm{XXZ}}]$ in the anisotropy variable $\Delta_{\mathrm{XXZ}}$
(note that Theorem~\ref{thm:6v} varies the spectral parameter at fixed $\Delta$,
whereas Proposition~\ref{prop:6v-controls}(2) varies $\Delta_{\mathrm{XXZ}}$).

\subsection{Theorem 2: Magnetic-Field 2D Ising Susceptibility}
Consider the ferromagnetic nearest-neighbor Ising model on $\Z^2$ with coupling
$J>0$, external field $h\in\R$, reduced coupling $K=\beta J>0$, and reduced
field $H=\beta h\in\R$. By Ott's weak-mixing analyticity
theorem~\cite[Cor.~1.4]{ott2020}, the infinite-volume pressure
$p(K,H)=\lim_{\Lambda\nearrow\Z^2}|\Lambda|^{-1}\log Z_\Lambda(K,H)$ (along
increasing boxes) is \emph{jointly real-analytic} in
$(K,H)\in(0,\infty)\times(\R\setminus\{0\})$. Its $H$-derivatives give the
magnetization $M(K,H)=\partial_H p(K,H)$ and reduced susceptibility
$X(K,H):=\beta^{-1}\chi(K,H)=\partial_H^2 p(K,H)$, which agrees with the
covariance sum $\sum_{x\in\Z^2}(\langle\sigma_0\sigma_x\rangle_{K,H}-\langle\sigma_0\rangle_{K,H}^2)$
via Griffiths monotonicity and the GHS inequality~\cite{ghs1970} (or
exponential clustering~\cite{ott2020}).

\begin{theorem}[Differential Transcendence of the Magnetic-Field 2D Ising Model]\label{thm:ising}
For the ferromagnetic square-lattice Ising model on $\Z^2$:
\begin{enumerate}
\item \textup{(Fixed physical field $h\ne 0$, irrational ratio.)}
  Let $J>0$ and $h\in\R\setminus\{0\}$ satisfy $a:=|h|/(2J)\notin\Q$. Then on
  every nonempty open interval $I\subset(0,\infty)$ of inverse temperatures
  $\beta$, each of the three physical temperature functions
  \[
    \beta\longmapsto p(\beta J,\beta h),\qquad
    \beta\longmapsto M(\beta J,\beta h),\qquad
    \beta\longmapsto \chi(\beta J,\beta h)
  \]
  is unconditionally D-transcendental over $\FDA(I)$ (and in particular obeys
  no nontrivial ADE over $\C(\beta,e^{-4\beta J},e^{-2\beta h})$).
\item \textup{(Fixed dimensionless field $H$, specialization from zero field.)}
  Let $t:=\tanh H\in(-1,1)$. On a complex bidisk around $(v,t)=(0,0)$
  ($v=\tanh K$), the reduced interaction pressure
  $\Psi(v,t):=p(K,H)-\log(2\cosh H)-2\log\cosh K$ and the reduced
  susceptibility $X(v,t)=1-t^2+((1-t^2)\partial_t)^2\Psi(v,t)$ expand as
  convergent power series $X(v,t)=\sum_{m=0}^{\infty}Q_m(t)v^m$ and
  $X(K,H)=\sum_{n=0}^{\infty}a_n(t)K^n$ with $Q_m(t),a_n(t)\in\Q[t^2]$.
  Invoking Theorem~1 of the preprint~\cite{h-iso} (that the high-temperature
  zero-field susceptibility $X(K,0)$ is D-transcendental over $\C(K)$), the
  finite-field susceptibility $K\mapsto\chi(K,H)$ is D-transcendental over
  $\FDA(I)$ on every nonempty open interval $I\subset(0,\infty)$ for
  \emph{every} transcendental $t=\tanh H\in(-1,1)\setminus\Qbar$. In
  particular, by Lindemann--Weierstrass, $K\mapsto\chi(K,H)$ is
  D-transcendental over $\FDA(I)$ for \emph{every} nonzero real algebraic
  reduced field $H\in\Qbar\cap\R^\times$.
\end{enumerate}
\end{theorem}

\begin{remark}[Relation to Luo--Tian~\cite{lt1,lt2} and All-$H\ne 0$ Extension]\label{rem:luo-tian}
In~\cite{lt1}, Luo and Tian proved differential transcendence of $p(K,H)$ in
$K$ at fixed dimensionless $H\ne 0$ outside a countable arithmetic set, using
droplet geometry and a polynomial-coefficient finite-minor argument
(\cite[Suppl.\ eqs.\ (S17)--(S18)]{lt1}); in~\cite{lt2}, they eliminated the
remaining exceptional algebraic-integer fugacities for both $p(K,H)$ and
$M(K,H)$ via Galois conjugation and near-square droplet asymptotics.
Theorem~\ref{thm:ising}(1) treats instead the fixed \emph{physical} field ray
$H=2aK\operatorname{sgn}(h)$ with irrational $a=|h|/(2J)$ and handles
$p,M,\chi$ simultaneously by a proof logically independent of~\cite{lt1,lt2}.
Theorem~\ref{thm:ising}(2) applies the finite-minor specialization mechanism
at zero field $t=0$ (invoking~\cite{h-iso}) to obtain susceptibility
differential transcendence directly for all transcendental $\tanh H$.
Furthermore, in Corollary~\ref{cor:all-H}, combining the locally uniform
convergence of $F_r(t)=t^{r^2}L_{2r}(1/t)$ proved in~\cite[Prop.~2]{lt2}
with a finite-place valuation argument for non-integral algebraic fugacities
extends susceptibility differential transcendence to \emph{every} real $H\ne 0$.
\end{remark}

\subsection{Theorem 3: Generic AQFT Observables}
Let $(\HH,\Omega,U(x),\A(\OO))$ be an algebraic quantum field theory in
spacetime dimension $d\ge 2$ on a separable Hilbert space $\HH$ with vacuum
$\Omega$, unitary translation group $U(x)=\exp(\ii P\cdot x)$ obeying the
spectrum condition $\operatorname{spec}(P)\subset\overline{V}_+$, and a
norm-complete local $C^*$- or von Neumann algebra $\A(\OO)\subset\B(\HH)$
attached to a nonempty open region $\OO\subset\R^d$. Let
$P^2=(P^0)^2-|\mathbf{P}|^2\ge 0$ be the self-adjoint invariant mass-squared
operator with spectral measure $E_{P^2}$. For any vector $\psi\in\HH$, the
finite positive Borel spectral measure
$\mu_\psi(B):=\langle\psi,E_{P^2}(B)\psi\rangle=\|E_{P^2}(B)\psi\|^2$ has
total mass $\|\psi\|^2<\infty$, so its K\"all\'en--Lehmann resolvent
\begin{equation}\label{eq:kl-resolvent}
  G_\psi(z):=\langle\psi,(P^2-z)^{-1}\psi\rangle
  =\int_{[0,\infty)}\frac{\dd\mu_\psi(s)}{s-z}
\end{equation}
is UV-finite and holomorphic on $\C\setminus[0,\infty)$.

\begin{theorem}[Generic Local-Observable AQFT Differential Transcendence]\label{thm:aqft}
Let $\B$ be a complex Banach space equipped with a bounded linear map
$\iota:\B\to\HH$ (for instance the complex local $C^*$- or von Neumann algebra
$\B=\A(\OO)$ with operator norm and $\iota(A)=A\Omega$, or $\B=\HH_0$), and
set $\HH_0:=\overline{\iota(\B)}\subset\HH$. Suppose that $\HH_0$
\emph{reduces} $P^2$---explicitly, $E_{P^2}(B)\HH_0\subseteq\HH_0$ for every
Borel set $B\subset[0,\infty)$---and that there exists a nonempty open
interval $I=(s_1,s_2)\subset(0,\infty)$ such that $E_{P^2}(J)|_{\HH_0}\ne 0$
for every nonempty open subinterval $J\subset I$. (More generally, it suffices
that $\Ran E_{P^2}(J)\cap\HH_0\ne\{0\}$ for every nonempty open $J\subset I$,
or even for arbitrarily many distinct points $\lambda\in(0,\infty)$ such that
$\Ran E_{P^2}(J)\cap\HH_0\ne\{0\}$ for every sufficiently small open
neighborhood $J$ of $\lambda$.) In particular, this holds for $\B=\A(\OO)$ in every
Reeh--Schlieder AQFT (where $\HH_0=\HH$) whose mass-squared spectrum contains
an open interval $(s_1,s_2)\subset(0,\infty)$, such as the free massive scalar
theory or theories admitting stable massive one-particle and two-particle
scattering states.

Then the set
\[
  \B_{\mathrm{DT}}:=\bigl\{A\in\B :
  G_{\iota(A)}(z)=\langle\iota(A),(P^2-z)^{-1}\iota(A)\rangle
  \text{ is D-transcendental over }\FDA(\C\setminus[0,\infty))\bigr\}
\]
is a dense $G_\delta$ (comeager) subset of the complex Banach space $\B$.
\end{theorem}

Proposition~\ref{prop:aqft-controls} demonstrates that universal differential
transcendence fails even in theories obeying Theorem~\ref{thm:aqft}: the
bounded local identity operator $A=\mathbf{1}\in\A(\OO)$ yields the rational
vacuum resolvent $G_{\mathbf{1}}(z)=-1/z$, and in the free massive scalar
theory any normalized smeared one-particle state
$\psi_f=\phi(f)\Omega/\|\phi(f)\Omega\|$ (affiliated with an unbounded
smeared field operator $\phi(f)$ outside $\A(\OO)$) yields the rational
propagator $G_{\psi_f}(z)=(m^2-z)^{-1}$. Separately, as a contrasting
one-parameter magnetic-field restriction, the critical-isotherm scaling
susceptibility $\chi_{\mathrm{sc}}(h)\propto|h|^{-14/15}$ of the 2D Ising
model is algebraic (order~$0$, also obeying a first-order linear ODE).

\section{Differential-Algebraic Preliminaries}\label{sec:prelim}

\begin{lemma}[Closure of $\FDA$ and Reparametrization Invariance]\label{lem:fda-closure}
Let $U$ be a connected nonempty open subset of $\C$ or a nonempty open real
interval, with ambient differential field $\MM(U)$ as
in~\eqref{eq:ambient-field} and derivation $\partial_t$.
\begin{enumerate}
\item $\FDA(U)$ is a differential subfield of $\MM(U)$. An element
  $g\in\MM(U)$ is D-transcendental over $\FDA(U)$ if and only if it is
  D-transcendental over $\C(t)$.
\item Let $V$ be a connected nonempty open subset of $\C$ (resp.\ open real
  interval) with coordinate $s$, and let $\phi:U\to V$ be a nonconstant
  analytic map with $\phi\in\FDA(U)$. An element $f\in\MM(V)$ is
  D-transcendental over $\FDA(V)$ if and only if the pullback $f\circ\phi\in\MM(U)$
  is D-transcendental over $\FDA(U)$.
\item If $g\in\MM(U)$ and $h\in\FDA(U)$, then $g$ is D-transcendental over
  $\FDA(U)$ if and only if $\partial_t g$ is D-transcendental over $\FDA(U)$,
  and if and only if $g+h$ is D-transcendental over $\FDA(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record the standard equivalence: for any differential subfield
$E\subset\MM(U)$ containing $\C$, an element $g\in\MM(U)$ is D-algebraic over
$E$ if and only if $\trdeg_E E\langle g\rangle_{\partial_t}<\infty$. Indeed,
if $\trdeg_E E\langle g\rangle_{\partial_t}=m<\infty$, then
$g,\partial_t g,\dots,\partial_t^m g$ are algebraically dependent over $E$.
Conversely, if $g$ is D-algebraic over $E$, choose a nonzero annihilator
$P\in E[Y_0,\dots,Y_m]\setminus\{0\}$ of \emph{minimal order} $m\ge 0$ and,
among those of order $m$, of \emph{minimal degree} in $Y_m$. If $m=0$, then
$g$ is algebraic over $E$, hence every $\partial_t^k g$ is algebraic over $E$
and $\trdeg_E E\langle g\rangle_{\partial_t}=0$. If $m\ge 1$, then in
characteristic~$0$ the formal separant $S:=\partial_{Y_m}P$ is nonzero of
strictly smaller $Y_m$-degree, so by minimality
$S(g,\dots,\partial_t^m g)\ne 0$ in $\MM(U)$. Differentiating
$P(g,\dots,\partial_t^m g)=0$ inductively expresses every $\partial_t^{m+k}g$
($k\ge 1$) as a rational function in $E(g,\partial_t g,\dots,\partial_t^m g)$,
so $\trdeg_E E\langle g\rangle_{\partial_t}\le m$.
\begin{enumerate}
\item If $f_1,\dots,f_k\in\FDA(U)$, then
  $\trdeg_{\C(t)}\C(t)\langle f_1,\dots,f_k\rangle_{\partial_t}\le\sum_i\trdeg_{\C(t)}\C(t)\langle f_i\rangle_{\partial_t}<\infty$,
  so $\FDA(U)$ is a differential field. If $g\in\MM(U)$ is D-algebraic over
  $\FDA(U)$, let $E\subset\FDA(U)$ be the differential subfield generated over
  $\C(t)$ by the finitely many coefficients of an annihilator of $g$. Then
  $\trdeg_{\C(t)}E<\infty$ and $\trdeg_E E\langle g\rangle_{\partial_t}<\infty$,
  so $\trdeg_{\C(t)}\C(t)\langle g\rangle_{\partial_t}\le\trdeg_{\C(t)}E\langle g\rangle_{\partial_t}<\infty$,
  giving $g\in\FDA(U)$.
\item Because $\phi:U\to V$ is nonconstant analytic and $V$ is connected, the
  identity theorem implies that pullback $\phi^*:\MM(V)\hookrightarrow\MM(U)$,
  $f\mapsto f\circ\phi$, is an injective field homomorphism (well-defined on
  quotients of analytic functions since the denominator does not vanish
  identically on $\phi(U)$). Suppose $f\in\FDA(V)$. Then
  $\trdeg_\C\C(s)\langle f\rangle_{\partial_s}<\infty$, hence the field
  $K:=\C(t)\langle\phi\rangle_{\partial_t}\bigl(f\circ\phi,f'\circ\phi,f''\circ\phi,\dots\bigr)\subset\MM(U)$
  has finite transcendence degree over $\C$. By the chain rule,
  $\partial_t(f^{(j)}\circ\phi)=\phi'\,(f^{(j+1)}\circ\phi)\in K$ for every
  $j\ge 0$, so $K$ is a $\partial_t$-differential field containing
  $\C(t)\langle f\circ\phi\rangle_{\partial_t}$; thus $f\circ\phi\in\FDA(U)$.
  Conversely, suppose $f\circ\phi\in\FDA(U)$. Then
  $L:=\C(t)\langle\phi,f\circ\phi\rangle_{\partial_t}\subset\MM(U)$ has finite
  transcendence degree over $\C$. Since $\phi'\ne 0$ in the field $\MM(U)$, the
  derivation $\widetilde{\partial}:=(\phi')^{-1}\partial_t$ preserves $L$ and
  satisfies $\widetilde{\partial}(\phi^*(h))=\phi^*(\partial_s h)$ for all
  $h\in\MM(V)$. Hence $\phi^*\bigl(\C(s)\langle f\rangle_{\partial_s}\bigr)\subset L$,
  giving $\trdeg_\C\C(s)\langle f\rangle_{\partial_s}\le\trdeg_\C L<\infty$,
  so $f\in\FDA(V)$.
\item Since $\C(t)\langle g\rangle_{\partial_t}$ is generated over
  $\C(t)\langle\partial_t g\rangle_{\partial_t}$ by the single element $g$,
  both have finite transcendence degree over $\C(t)$ simultaneously; invariance
  under $g\mapsto g+h$ ($h\in\FDA(U)$) follows from~(1).
\end{enumerate}
\end{proof}

\begin{lemma}[Autonomous Constant-Coefficient ADE Elimination]\label{lem:autonomous}
Let $D$ be a derivation on a field $L\supset\C$ with $D(\C)=0$, and let
$E\subset L$ be a $D$-differential subfield satisfying $\C\subset E$ and
$\trdeg_\C E=r<\infty$. If $f\in L$ is D-algebraic over $E$ with respect to
$D$, then there exist $M\ge 0$ and a nonzero polynomial
$P\in\C[Y_0,Y_1,\dots,Y_M]\setminus\{0\}$ with constant coefficients such that
$P(f,Df,\dots,D^M f)=0$.
\end{lemma}

\begin{proof}
Choosing an annihilator of $f$ over $E$ of minimal order $m\ge 0$ and minimal
degree in $Y_m$ ensures a nonvanishing evaluated separant and gives
$\trdeg_E E\langle f\rangle_D\le m$ (as in Lemma~\ref{lem:fda-closure}). Hence
$\trdeg_\C\C\langle f\rangle_D\le\trdeg_\C E\langle f\rangle_D\le r+m$.
Setting $M:=r+m$, the $M+1$ elements $f,Df,\dots,D^M f$ are algebraically
dependent over $\C$.
\end{proof}

\begin{lemma}[Free-Orbit Principal-Part Obstruction]\label{lem:orbit-pp}
Let $r(x)\in\C(x)$ be a rational function.
\begin{enumerate}
\item \textup{(Multiplicative $q$-difference case.)} Fix $\tilde{q}\in\C^*$
  that is \emph{not} a root of unity (so every $\tilde{q}^{\Z}$-orbit in $\C^*$
  is free; in particular this holds whenever $|\tilde{q}|\ne 1$ or
  $\tilde{q}=e^{\ii\alpha}$ with $\alpha/\pi\notin\Q$). Let
  $\sigma_{\tilde{q}}(g)(x):=g(\tilde{q}x)$ and $\delta:=x\frac{\dd}{\dd x}$.
  For any $g\in\C(x)$ and $p\in\C^*$, let
  $\PP_p^{\log}(g)(w)\in w^{-1}\C[w^{-1}]$ denote the principal part at $w=0$
  of $g(p e^w)$. Suppose $r(x)$ has only simple poles in $\C^*$, so that
  \[
    r(x) = A(x) + \sum_{p\in S} \frac{\alpha_p\, p}{x-p}
  \]
  with $A\in\C[x,x^{-1}]$, finite $S\subset\C^*$, and $\alpha_p\in\C$. If
  there exists a $\tilde{q}^{\Z}$-orbit $\OO=\tilde{q}^{\Z}p_0\subset\C^*$ such
  that $\sum_{p\in\OO\cap S}\alpha_p\ne 0$, then for \emph{every} nonzero
  operator $L(\delta)=\sum_{j=0}^{m}c_j\delta^j\in\C[\delta]\setminus\{0\}$,
  there is no $g\in\C(x)$ satisfying
  \begin{equation}\label{eq:q-telescoping}
    L(\delta)\bigl(r(x)\bigr) = g(\tilde{q}x) - g(x).
  \end{equation}
\item \textup{(Additive shift case.)} Let $\sigma_1(g)(w):=g(w+1)$ and
  $\partial_w:=\frac{\dd}{\dd w}$. Suppose $r(w)\in\C(w)$ has only simple poles
  in $\C$, so $r(w)=A(w)+\sum_{p\in S}\frac{\alpha_p}{w-p}$ with $A\in\C[w]$.
  If there exists a $\Z$-orbit $\OO=p_0+\Z\subset\C$ such that
  $\sum_{p\in\OO\cap S}\alpha_p\ne 0$, then for every nonzero operator
  $L(\partial_w)=\sum_{j=0}^{m}c_j\partial_w^j\in\C[\partial_w]\setminus\{0\}$,
  there is no $g\in\C(w)$ satisfying $L(\partial_w)(r(w))=g(w+1)-g(w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{enumerate}
\item For any $g\in\C(x)$ and $p\in\C^*$,
  $(\sigma_{\tilde{q}}g)((\tilde{q}^{-1}p)e^w)=g(p e^w)$, so
  $\PP_{\tilde{q}^{-1}p}^{\log}(\sigma_{\tilde{q}}g)=\PP_p^{\log}(g)$. Because
  $g$ has only finitely many poles in $\C^*$ and the orbit $\OO=\tilde{q}^{\Z}p_0$
  is free, summing over $p\in\OO$ yields a finite telescoping sum:
  \[
    \sum_{p\in\OO}\PP_p^{\log}\bigl(\sigma_{\tilde{q}}g-g\bigr)(w)
    =\sum_{p\in\OO}\PP_{\tilde{q}p}^{\log}(g)(w)-\sum_{p\in\OO}\PP_p^{\log}(g)(w)=0.
  \]
  Meanwhile, $A\in\C[x,x^{-1}]$ is holomorphic on $\C^*$, so $L(\delta)A$ has
  zero principal part at every $p\in\C^*$. Near $x=p\in S$, setting $x=p e^w$
  turns $\delta$ into $\frac{\dd}{\dd w}$ and
  $\frac{p}{x-p}=\frac{1}{e^w-1}=\frac{1}{w}-\frac{1}{2}+O(w)$, so
  $\PP_p^{\log}\bigl(\delta^j\frac{p}{x-p}\bigr)(w)=\frac{(-1)^j j!}{w^{j+1}}$
  for every $j\ge 0$, while all other simple fractions are holomorphic at
  $x=p$. Summing over $p\in\OO$ gives
  \[
    \sum_{p\in\OO}\PP_p^{\log}\bigl(L(\delta)r\bigr)(w)
    =\left(\sum_{p\in\OO\cap S}\alpha_p\right)
     \sum_{j=0}^{m} c_j\,\frac{(-1)^j j!}{w^{j+1}}\in w^{-1}\C[w^{-1}].
  \]
  If~\eqref{eq:q-telescoping} held, this polynomial in $w^{-1}$ would vanish
  identically, forcing $c_j=0$ for all $0\le j\le m$, contradicting $L\ne 0$.
\item Identical, using $w=p+u$, $\PP_{p-1}(\sigma_1 g)(u)=\PP_p(g)(u)$, and
  $\PP_p\bigl(\partial_w^j(w-p)^{-1}\bigr)(u)=(-1)^j j!\,u^{-(j+1)}$.
\end{enumerate}
\end{proof}

\section{Complete Classification of the Six-Vertex Free Energy for \texorpdfstring{$\Delta<1$}{Delta < 1}}\label{sec:6v}

\subsection{Antiferroelectric Phase \texorpdfstring{$\Delta<-1$}{Delta < -1}: Proof of Theorem~\ref{thm:6v}(1)}
Fix $\Delta=-\cosh\zeta<-1$ ($\zeta>0$), set $q:=e^{-2\zeta}\in(0,1)$, and take
$r=\sinh(\zeta/2)$ in~\eqref{eq:6v-param-m} so that for
$u=\theta\zeta/\pi\in(0,\zeta/2]$ ($a\ge b>0$),
\begin{equation}\label{eq:6v-weights-std}
  a(u)=\sinh(\zeta-u),\qquad b(u)=\sinh u,\qquad c=\sinh\zeta.
\end{equation}
With $x:=e^{2u}\in(1,q^{-1/2}]$, the physical weight ratio is the M\"obius
transformation
\begin{equation}\label{eq:6v-mobius}
  \tau := \frac{b(u)}{a(u)}
  = \frac{x-1}{q^{-1/2}-q^{1/2}x}\in\C(x),
  \qquad x=\frac{1+q^{-1/2}\tau}{1+q^{1/2}\tau}\in\C(\tau).
\end{equation}
By~\eqref{eq:6v-fe-m} (Theorem~1 of~\cite{dckkmt}), since
$\log\sinh(\zeta-u)+u=\log(\frac{1}{2}q^{-1/2})+\log(1-qx)$,
\begin{equation}\label{eq:6v-Fx}
  F(x):=f(a(u),b(u),c)=\log\!\left(\frac{q^{-1/2}}{2}\right)+\log(1-qx)+S(x),
  \qquad S(x):=\sum_{n=1}^{\infty}\frac{q^n(x^n-x^{-n})}{n(1+q^n)}.
\end{equation}
The Laurent series $S(x)$ converges normally on the annulus
$A_q:=\{x\in\C : q<|x|<q^{-1}\}$. Under $x\mapsto q^{-1}x^{-1}$ (which swaps
$a\leftrightarrow b$), for $1<|x|<q^{-1}$ we have
$S(q^{-1}x^{-1})-S(x)=\sum_{n=1}^\infty(x^{-n}-q^n x^n)/n=-\log(1-x^{-1})+\log(1-qx)$,
whence $F(q^{-1}x^{-1})=F(x)$. Thus~\eqref{eq:6v-Fx} agrees with the physical
bulk free energy analytically across the entire open interval $x\in(1,q^{-1})$.

Set $\delta:=x\frac{\dd}{\dd x}$ and define on $A_q$:
\begin{equation}\label{eq:6v-Gx}
  G(x):=\delta S(x)=\delta F(x)+\frac{qx}{1-qx}
  =\sum_{n=1}^{\infty}\frac{q^n(x^n+x^{-n})}{1+q^n}
  =\sum_{k=1}^{\infty}(-1)^{k-1}\!\left(\frac{q^k x}{1-q^k x}
  +\frac{q^k}{x-q^k}\right).
\end{equation}
On any compact $K\subset\C^*\setminus\{q^k : k\in\Z\setminus\{0\}\}$ with
$0<r_{\min}\le|x|\le r_{\max}<\infty$, the $k$-th summand is bounded in modulus
by $2(r_{\max}+r_{\min}^{-1})q^k$ once $q^k r_{\max}\le\frac{1}{2}$ and
$q^k\le\frac{1}{2}r_{\min}$, so~\eqref{eq:6v-Gx} extends $G(x)$ to a
single-valued meromorphic function on $\C^*$ with simple poles at
$\{q^k : k\in\Z\setminus\{0\}\}$.

On $1<|x|<q^{-1}$, both $x$ and $qx$ lie in $A_q$, and directly from the
Laurent series:
\[
  G(qx)+G(x)=\sum_{n=1}^{\infty}(q^n x^n+x^{-n})
  =\frac{qx}{1-qx}+\frac{1}{x-1}=:R(x).
\]
By meromorphic continuation this holds globally on $\C^*$. Substituting
$x\mapsto qx$ and subtracting yields
\begin{equation}\label{eq:6v-q2}
  G(q^2 x)-G(x)=R(qx)-R(x)=:b(x)
  =-\frac{1}{x-1}+\frac{2q^{-1}}{x-q^{-1}}-\frac{q^{-2}}{x-q^{-2}}.
\end{equation}
The poles $S=\{1,q^{-1},q^{-2}\}$ of $b(x)$ are all simple with
$\delta$-residues $\alpha_1=-1$, $\alpha_{q^{-1}}=+2$, $\alpha_{q^{-2}}=-1$.
Since $\tilde{q}:=q^2\in(0,1)$, $q^{-1}\notin q^{2\Z}$, so $S$ partitions into
two disjoint free $q^{2\Z}$-orbits with nonzero residue sums:
$\alpha_1+\alpha_{q^{-2}}=-2\ne 0$ on $q^{2\Z}$ and $\alpha_{q^{-1}}=+2\ne 0$
on $q^{-1}q^{2\Z}$. By Lemma~\ref{lem:orbit-pp}(1), no nonzero
$L(\delta)\in\C[\delta]\setminus\{0\}$ and no $g\in\C(x)$ satisfy
$L(\delta)(b)=g(q^2x)-g(x)$. Since $G$ is meromorphic on $\C^*$ and $|q^2|\ne 1$,
Hardouin--Singer~\cite[Cor.~3.2]{hs2008} proves that $G(x)$ is
D-transcendental over $\GG_{q^2}(x)$ (for $\delta=x\partial_x$, hence for
$\partial_x$).

If $F(x)$ were D-algebraic over $\FDA(I)$ on a nonempty open interval
$I\subset(1,q^{-1})$, then Lemma~\ref{lem:fda-closure}(1) and~(3) would give a
nontrivial polynomial ADE over $\C(x)$ for $G(x)$ on $I$, which by the identity
theorem would hold globally on $\C^*$, contradicting D-transcendence over
$\GG_{q^2}(x)\supset\C(x)$. Passing to $u=\frac{1}{2}\log x$, to $\tau=b/a$
via~\eqref{eq:6v-mobius}, and to $F(x)+\log\lambda(x)$ for any regular
algebraic normalization branch $\lambda$ on $I$ (as $\lambda$ is positive
real-analytic and algebraic on $I$, $\partial_x\log\lambda=\lambda'/\lambda$ lies in $\FDA(I)$)
follows immediately from Lemma~\ref{lem:fda-closure}. This proves
Theorem~\ref{thm:6v}(1). \qed

\subsection{Critical Boundary \texorpdfstring{$\Delta=-1$}{Delta = -1}: Proof of Theorem~\ref{thm:6v}(2)}
Take $r=1$ in~\eqref{eq:6v-fe-crit}, so $a=2(1-v)$, $b=2v$, $c=2$ for
$v\in(0,1/2]$, and
\[
  f(2(1-v),2v,2)=\log(2v)+I(v), \qquad
  I(v):=\int_0^{\infty}\frac{\sinh(2(1-v)t)}{\cosh t}\,\frac{e^{-t}}{t}\dd t.
\]
On any compact interval $[\varepsilon,1-\varepsilon]\subset(0,1)$, the
derivative $-2\frac{\cosh(2(1-v)t)}{\cosh t}e^{-t}$ is uniformly bounded in
modulus by the integrable majorant $4e^{-2\varepsilon t}$. Differentiating
under the integral sign, substituting $s=2t$, and using
$\int_0^\infty\frac{e^{-\alpha s}}{1+e^{-s}}\dd s=\frac{1}{2}[\psi(\frac{\alpha+1}{2})-\psi(\frac{\alpha}{2})]$
($\Rea\alpha>0$) gives, for every $v\in(0,1)$,
\begin{equation}\label{eq:6v-Iprime}
  I'(v)=\frac{1}{2}\left[\psi\!\left(\frac{v}{2}\right)-\psi\!\left(\frac{v+1}{2}\right)
  +\psi\!\left(\frac{2-v}{2}\right)-\psi\!\left(\frac{3-v}{2}\right)\right]
  =\frac{\dd}{\dd v}\log\frac{\Gamma\!\left(\frac{v}{2}\right)\Gamma\!\left(\frac{3-v}{2}\right)}
  {\Gamma\!\left(\frac{v+1}{2}\right)\Gamma\!\left(\frac{2-v}{2}\right)}.
\end{equation}
For $v\in[\frac{1}{2},1]$, $\sinh(2(1-v)t)\le 2(1-v)t\cosh t$, so the
integrand of $I(v)$ is bounded by $2(1-v)e^{-t}$, whence $I(v)\to 0$ as
$v\to 1^-$; the Gamma logarithm on the right-hand side of~\eqref{eq:6v-Iprime}
also tends to $\log 1=0$ at $v=1$. Hence~\eqref{eq:6v-gamma} holds on
$(0,1/2]$. Furthermore, using $v\Gamma(v/2)=2\Gamma(1+v/2)$, the exponential of
the right-hand side of~\eqref{eq:6v-gamma} equals
\[
  e^{F(v)}=4\,\frac{\Gamma\!\left(1+\frac{v}{2}\right)\Gamma\!\left(\frac{3-v}{2}\right)}
  {\Gamma\!\left(\frac{1+v}{2}\right)\Gamma\!\left(1-\frac{v}{2}\right)},
\]
which is manifestly invariant under $v\mapsto 1-v$. By $a\leftrightarrow b$
symmetry of the six-vertex model,~\eqref{eq:6v-gamma} therefore represents the
physical bulk free energy throughout the entire open interval $v\in(0,1)$.

Let $\FF_1$ denote the field of $1$-periodic meromorphic functions on $\C$. Set
$w:=v/2$ and define the meromorphic function on $\C$:
\[
  \widetilde{H}(w):=I'(2w)=\frac{1}{2}\Bigl[\psi(w)-\psi\!\bigl(w+\tfrac{1}{2}\bigr)
  +\psi(1-w)-\psi\!\bigl(\tfrac{3}{2}-w\bigr)\Bigr].
\]
Applying $\psi(z+1)-\psi(z)=1/z$ gives
\[
  \widetilde{H}(w+1)-\widetilde{H}(w)
  =\frac{1}{w}-\frac{1/2}{w+\frac{1}{2}}-\frac{1/2}{w-\frac{1}{2}}.
\]
The poles $\{0,-\frac{1}{2},\frac{1}{2}\}$ split into the two disjoint
$\Z$-orbits $\Z$ (residue sum $+1\ne 0$) and $\frac{1}{2}+\Z$ (residue sum
$-1\ne 0$). By Lemma~\ref{lem:orbit-pp}(2) and
Hardouin--Singer~\cite[Cor.~3.2]{hs2008} (shift case), $\widetilde{H}(w)$ is
D-transcendental over $\FF_1(w)$, so $I'(v)$ is D-transcendental over
$\FF_2(v)$ (as $w=v/2$ turns $1$-periodicity into $2$-periodicity and scales
$\partial_v$ by~$2$). Transfer to $f(2(1-v),2v,2)$, to $f(1,b,1+b)$ (where
$b=v/(1-v)$ is M\"obius in $v$), and to any regular algebraic normalization
follows from Lemma~\ref{lem:fda-closure}, proving Theorem~\ref{thm:6v}(2). \qed

\subsection{Disordered Phase \texorpdfstring{$-1<\Delta<1$}{-1 < Delta < 1}: Proof of Theorem~\ref{thm:6v}(3)}
Fix $\Delta=-\cos\zeta\in(-1,1)$ with $\zeta\in(0,\pi)$, and choose
$r=\sin(\zeta/2)$ in~\eqref{eq:6v-param-ml} so that
$a(s)=\sin s$, $b(s)=\sin(\zeta-s)$, $c=\sin\zeta$ for
$s=(1-\theta/\pi)\zeta\in[\zeta/2,\zeta)$ ($a\ge b>0$). Setting
$x:=e^{2\ii s}$ and $\eta:=e^{2\ii\zeta}$, the physical weight ratio is again
M\"obius in $x$:
\begin{equation}\label{eq:6v-ml-mobius}
  \tau:=\frac{b(s)}{a(s)}=\frac{\sin(\zeta-s)}{\sin s}
  =\frac{\eta^{1/2}-\eta^{-1/2}x}{x-1}\in\C(x).
\end{equation}
By~\eqref{eq:6v-fe-ml}, $F(s)=\log\sin(\zeta-s)+I(s)$ on $[\zeta/2,\zeta)$,
where
\[
  I(s):=\int_0^{\infty}\frac{\sinh(2st)}{\cosh(\zeta t)}
  \frac{\sinh((\pi-\zeta)t)}{t\sinh(\pi t)}\dd t,
  \qquad
  J(s):=I'(s)=2\int_0^{\infty}\frac{\cosh(2st)\sinh((\pi-\zeta)t)}
  {\cosh(\zeta t)\sinh(\pi t)}\dd t.
\]
As $t\to\infty$, the integrand of $J(s)$ decays as $O(e^{2(|\Rea s|-\zeta)t})$,
so $I(s)$ and $J(s)$ are holomorphic on the strip $|\Rea s|<\zeta$ and $J$ is
even ($J(-s)=J(s)$).

\begin{lemma}[Massless Shift Recurrence and $a\leftrightarrow b$ Symmetry]\label{lem:ml-shift}
For every $\zeta\in(0,\pi)$, $J(s)$ extends to a single-valued meromorphic
function on $\C$ satisfying
\begin{equation}\label{eq:ml-shift}
  J(s+\zeta)+J(s)=\cot(s+\zeta)-\cot s.
\end{equation}
Consequently, $F(\zeta-s)=F(s)$ for all $s\in(0,\zeta)$, so
$F(s)=\log\sin(\zeta-s)+I(s)$ gives the physical bulk free energy across the
entire open interval $s\in(0,\zeta)$.
\end{lemma}

\begin{proof}
For $-\zeta<\Rea s<0$, both $s$ and $s+\zeta$ lie in the convergence strip
$|\Rea w|<\zeta$. Using $\cosh(2(s+\zeta)t)+\cosh(2st)=2\cosh((2s+\zeta)t)\cosh(\zeta t)$
cancels $\cosh(\zeta t)$ in the denominator, and the product-to-sum identity
$2\cosh A\sinh B=\sinh(A+B)-\sinh(A-B)$ gives
\[
  J(s+\zeta)+J(s)
  =2\int_0^{\infty}\frac{\sinh((\pi+2s)t)+\sinh((\pi-2(s+\zeta))t)}{\sinh(\pi t)}\dd t.
\]
Because $-\zeta<\Rea s<0$ and $\zeta\in(0,\pi)$, both
$\pi+2\Rea s\in(\pi-2\zeta,\pi)\subset(-\pi,\pi)$ and
$\pi-2\Rea(s+\zeta)\in(\pi-2\zeta,\pi)\subset(-\pi,\pi)$ lie strictly inside
$(-\pi,\pi)$. Applying the classical integral
$\int_0^\infty\frac{\sinh(\alpha t)}{\sinh(\pi t)}\dd t=\frac{1}{2}\tan(\frac{\alpha}{2})$
($|\Rea\alpha|<\pi$) yields
\[
  J(s+\zeta)+J(s)
  =\tan\!\left(\frac{\pi}{2}+s\right)+\tan\!\left(\frac{\pi}{2}-(s+\zeta)\right)
  =\cot(s+\zeta)-\cot s.
\]
Iterating $J(s\pm\zeta)=\pm(\cot(s\pm\zeta)-\cot s)-J(s)$ extends $J$
meromorphically from $|\Rea s|<\zeta$ to all of $\C$, proving~\eqref{eq:ml-shift}.
For $s\in(0,\zeta)$, $s-\zeta\in(-\zeta,0)$ and $J(\zeta-s)=J(s-\zeta)$, so
\[
  \frac{\dd}{\dd s}\bigl[F(\zeta-s)-F(s)\bigr]
  =\cot s+\cot(\zeta-s)-J(\zeta-s)-J(s)
  =\cot s-\cot(s-\zeta)-J(s-\zeta)-J(s)=0.
\]
Since $F(\zeta-s)=F(s)$ at $s=\zeta/2$, $F(\zeta-s)=F(s)$ on $(0,\zeta)$,
matching $a\leftrightarrow b$ symmetry.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:6v}(3): Rational Case $\zeta/\pi\in\Q$]
Write $\zeta=\pi p/q$ with coprime integers $0<p<q$. Restrict first to
$s\in\bigl((p-1)\frac{\pi}{q},p\frac{\pi}{q}\bigr)\subset(0,\zeta)$ so that
$A:=p-\frac{qs}{\pi}\in(0,1)$. Rewriting the hyperbolic functions in $J(s)$ as
exponentials and substituting $x=e^{-2\pi t/q}\in(0,1)$ (so
$e^{-2\zeta t}=x^p$, $e^{-2\pi t}=x^q$, $e^{-2(\pi-\zeta)t}=x^{q-p}$,
$e^{(2s-2\zeta)t}=x^A$, $e^{(-2s-2\zeta)t}=x^{2p-A}$, $\dd t=-\frac{q}{2\pi}\frac{\dd x}{x}$) gives
\[
  J(s)=\frac{q}{\pi}\int_0^{1}\bigl(x^A+x^{2p-A}\bigr)R_{p,q}(x)\,\frac{\dd x}{x},
  \qquad R_{p,q}(x):=\frac{1-x^{q-p}}{(1+x^p)(1-x^q)}.
\]
In the second summand, substituting $x=1/y$ ($y\in(1,\infty)$) satisfies
$y^{-(2p-A)}R_{p,q}(y^{-1})=y^A R_{p,q}(y)$, so the two intervals combine into
the Mellin integral
\begin{equation}\label{eq:ml-mellin}
  J(s)=\frac{q}{\pi}\int_0^{\infty} x^{A-1} R_{p,q}(x)\dd x
  \qquad (0<A<1).
\end{equation}
The apparent singularity of $R_{p,q}(x)$ at $x=1$ is removable (both
$1-x^{q-p}$ and $1-x^q$ vanish simply at $x=1$), all poles of $R_{p,q}$ lie on
$|x|=1$, $x\ne 1$ (none on $[0,\infty)$), and $R_{p,q}(x)=O(x^{-2p})=O(x^{-2})$
as $x\to\infty$. Since $\gcd(p,q)=1$, the only possible common root of
$1+x^p=0$ and $1-x^q=0$ is $x=-1$ (when $p$ is odd and $q$ is even), so every
pole $-w_k$ of $R_{p,q}$ has order $m_k\in\{1,2\}$ and satisfies
$w_k\in\C\setminus(-\infty,0]$ (in fact $w_k$ is a root of unity). Writing
$R_{p,q}(x)=\sum_k\sum_{j=1}^{m_k} c_{k,j}(x+w_k)^{-j}$ and evaluating each
convergent Mellin integral on $0<A<1$ via analytic continuation in
$w\in\C\setminus(-\infty,0]$ from $w>0$ (using the Beta integral and Euler's
reflection formula $\Gamma(A)\Gamma(1-A)=\pi/\sin(\pi A)$),
\[
  \int_0^{\infty}\frac{x^{A-1}}{(x+w)^j}\dd x
  = e^{(A-j)\Log w}\,\frac{\Gamma(A)\Gamma(j-A)}{\Gamma(j)}
  =\begin{cases}
     e^{(A-1)\Log w}\,\dfrac{\pi}{\sin(\pi A)}, & j=1,\\[7pt]
     e^{(A-2)\Log w}\,(1-A)\,\dfrac{\pi}{\sin(\pi A)}, & j=2,
   \end{cases}
\]
we see that $J(s)$ is a finite $\C$-linear combination of
$e^{A\Log w_k}\csc(\pi A)$ and $A e^{A\Log w_k}\csc(\pi A)$ on
$s\in((p-1)\frac{\pi}{q},\zeta)$, hence by analytic continuation on all of
$(0,\zeta)$. In particular, $J(s)$ is elementary and D-algebraic over $\C(s)$,
so $F(s)$ is D-algebraic over $\C(s)$. Moreover, since each $w_k$ is a root of
unity, $\frac{q}{\pi\ii}\Log w_k\in\Q$, so each $e^{A\Log w_k}\csc(\pi A)$ is
algebraic over $\C(x)$ ($x=e^{2\ii s}$), while $A=p-\frac{q}{2\pi\ii}\log x$
introduces at most a linear factor of $\log x$. For any regular algebraic
normalization $\lambda$ (algebraic over $\C(x)=\C(\tau)$),
$\partial_x\log\lambda=\lambda'/\lambda$ is algebraic over $\C(x)$ and hence
D-finite; by closure of D-finite functions under sums, products, and
integration, $F(x)+\log\lambda(x)$ is D-finite in $x$ and therefore in
$\tau=b/a$ by~\eqref{eq:6v-ml-mobius}.

For square ice ($\Delta=\frac{1}{2}$, $\zeta=\frac{2\pi}{3}$, $p=2, q=3$),
$R_{2,3}(x)=\frac{1}{(1+x^2)(1+x+x^2)}=-\frac{x}{1+x^2}+\frac{x+1}{1+x+x^2}$
has only simple poles at $\pm\ii$ and $e^{\pm 2\pi\ii/3}$; summing the four
residues yields
\[
  J(s)=\frac{3}{\sin(\pi A)}\left[-\frac{\sin(\pi A)}{2\cos(\pi A/2)}
  +\frac{2}{\sqrt{3}}\left(\sin\frac{\pi A}{3}-\sin\frac{\pi(A-1)}{3}\right)\right]
  =\frac{3}{2\cos(3s/2)}-\frac{2\sqrt{3}\sin s}{\sin(3s)}
\]
upon substituting $A=2-3s/\pi$, proving~\eqref{eq:square-ice-J} (at the
symmetric point $s=\pi/3$, the two simple poles cancel with removable limit
$J(\pi/3)=1/\sqrt{3}$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:6v}(3): Irrational Case $\zeta/\pi\notin\Q$]
Iterating~\eqref{eq:ml-shift} once gives
\begin{equation}\label{eq:ml-shift2}
  J(s+2\zeta)-J(s)=\cot(s+2\zeta)-2\cot(s+\zeta)+\cot s.
\end{equation}
Set $x:=e^{2\ii s}$, $\eta:=e^{2\ii\zeta}$, $\delta:=x\frac{\dd}{\dd x}=\frac{1}{2\ii}\frac{\dd}{\dd s}$,
and define the shift automorphism $\sigma(g)(x):=g(\eta^2 x)$ on $\C(x)$
(corresponding to $s\mapsto s+2\zeta$ and commuting with $\delta$). Since
$\cot s=\ii\frac{x+1}{x-1}=\ii+\frac{2\ii}{x-1}=:C(x)$,~\eqref{eq:ml-shift2}
reads $J(s+2\zeta)-J(s)=B(e^{2\ii s})$, where
\begin{equation}\label{eq:ml-B}
  B(x):=C(\eta^2 x)-2C(\eta x)+C(x)
  =\frac{2\ii}{x-1}-\frac{4\ii\,\eta^{-1}}{x-\eta^{-1}}+\frac{2\ii\,\eta^{-2}}{x-\eta^{-2}}\in\C(x).
\end{equation}
Because $\zeta/\pi\notin\Q$, $\eta=e^{2\ii\zeta}$ is not a root of unity;
hence $\eta^2$ is not a root of unity, every $\eta^{2\Z}$-orbit in $\C^*$ is
free, and $\eta^{-1}\notin\eta^{2\Z}$. Notice also that any $r\in\C(x)$
satisfying $r(\eta^2 x)=r(x)$ is constant ($r\in\C$), because its finite sets
of zeros and poles in $\C^*$ are $\eta^{2\Z}$-invariant and hence empty, and
comparing leading powers of $x$ gives degree~$0$.

Suppose for contradiction that $F$ is D-algebraic over $\FDA$ on a nonempty
open interval $I\subset(0,\zeta)$. By Lemma~\ref{lem:fda-closure}, $J(s)$ is
D-algebraic over $\C(s)$ on $I$, hence (by Lemma~\ref{lem:autonomous}) obeys a
nontrivial constant-coefficient ADE with respect to $\delta=\frac{1}{2\ii}\partial_s$
on $I$, and by analytic continuation on all of $\C$. In particular, viewing
$y(s):=J(s)$ as a meromorphic function on $\C$, there exist $m\ge 0$ and a
nonzero polynomial $P\in\C(x)[Y_0,\dots,Y_m]\setminus\{0\}$ such that
$P(e^{2\ii s}; y(s),\delta y(s),\dots,\delta^m y(s))\equiv 0$ on $\C$.

Fix a graded monomial order $\prec$ on $\C(x)[Y_0,\dots,Y_m]$ (ordering first
by total $Y$-degree, then lexicographically). Among all nonzero polynomials
$P\in\C(x)[Y_0,\dots,Y_m]\setminus\{0\}$ annihilating
$(y,\delta y,\dots,\delta^m y)$ on $\C$, choose $P$ with \emph{minimal leading
monomial} $\LM(P)$ and normalize the coefficient of $\LM(P)$ to~$1$. Since
$e^{2\ii s}$ is nonconstant, $d:=\deg_Y(P)\ge 1$. Write
$P=P_d+P_{d-1}+\dots+P_0$ by homogeneous $Y$-degree, and set
$\mathbf{b}:=(B,\delta B,\dots,\delta^m B)\in\C(x)^{m+1}$. Shifting
$s\mapsto s+2\zeta$ in $P(e^{2\ii s}; y,\dots,\delta^m y)\equiv 0$ yields
$(\sigma P)(e^{2\ii s}; y+B,\dots,\delta^m y+\delta^m B)\equiv 0$, where
$\sigma P$ applies $\sigma$ to the coefficients of $P$ in $\C(x)$. Define
\[
  Q(Y):=(\sigma P)(Y+\mathbf{b})-P(Y)\in\C(x)[Y_0,\dots,Y_m].
\]
Then $Q$ annihilates $(y,\delta y,\dots,\delta^m y)$ on $\C$. Expanding
$(Y+\mathbf{b})^\alpha=Y^\alpha+(\text{terms of degree}<|\alpha|)$ shows that
the top homogeneous part of $(\sigma P)(Y+\mathbf{b})$ is $(\sigma P_d)(Y)$,
whose leading monomial is $\LM(P)$ with coefficient $\sigma(1)=1$. Thus
$\LM(P)$ cancels in $Q$, so by minimality of $\LM(P)$ we must have
$Q(Y)\equiv 0$ identically in $\C(x)[Y_0,\dots,Y_m]$, i.e.
\[
  (\sigma P)(Y+\mathbf{b})=P(Y).
\]
Comparing homogeneous degree-$d$ parts gives $\sigma(P_d)=P_d$, so every
coefficient of $P_d$ is fixed by $\sigma$ and therefore lies in $\C$:
$P_d\in\C[Y_0,\dots,Y_m]\setminus\{0\}$. Comparing homogeneous degree-$(d-1)$
parts then yields
\[
  P_{d-1}(Y)-(\sigma P_{d-1})(Y)=\sum_{j=0}^{m}(\delta^j B)\,\frac{\partial P_d}{\partial Y_j}(Y).
\]
Since $d\ge 1$ in characteristic~$0$, some partial derivative
$\partial_{Y_{j_0}}P_d\in\C[Y_0,\dots,Y_m]$ is nonzero; choose a monomial
$Y^\alpha$ ($|\alpha|=d-1$) with nonzero coefficient $c_{j_0}\in\C^*$ in
$\partial_{Y_{j_0}}P_d$. Extracting the coefficient of $Y^\alpha$ from both
sides gives
\[
  L(\delta)(B):=\sum_{j=0}^{m}c_j(\delta^j B) = \sigma(\tilde{g})-\tilde{g},
  \qquad \tilde{g}:=-\,[Y^\alpha]P_{d-1}\in\C(x),
\]
where $L(\delta)\in\C[\delta]\setminus\{0\}$ (as $c_{j_0}\ne 0$). However, the
simple poles $\{1,\eta^{-1},\eta^{-2}\}$ of $B(x)$ in~\eqref{eq:ml-B} have
$\delta$-residues $(+2\ii,-4\ii,+2\ii)$, summing to $+4\ii\ne 0$ on the free
orbit $\eta^{2\Z}$ and $-4\ii\ne 0$ on $\eta^{-1}\eta^{2\Z}$. This
contradicts Lemma~\ref{lem:orbit-pp}(1). Transfer to $x$, $\tau=b/a$, and any
regular algebraic normalization follows from Lemma~\ref{lem:fda-closure}.
\end{proof}

\subsection{Explicit Controls: Free Fermions (\texorpdfstring{$\Delta=0$}{Delta = 0}) and Baxter's XXZ Magnetization}

\begin{proposition}[Free-Fermion Fuchsian ODE and Third-Order ADE for Baxter's $s_0$]\label{prop:6v-controls}
\leavevmode
\begin{enumerate}
\item \textup{(Free-fermion line $\Delta=0$, $\zeta=\pi/2$.)}
  With $a=\sqrt{1-b^2}$, $b=\sin(\pi v/2)\in(0,1)$, and $c=1$, the bulk free
  energy $f_0(b):=f(\sqrt{1-b^2},b,1)$ satisfies
  \begin{equation}\label{eq:6v-d0-deriv}
    f_0'(b) = \frac{\frac{2}{\pi}\arcsin b - b^2}{b(1-b^2)},
  \end{equation}
  obeys the explicit third-order inhomogeneous linear Fuchsian ODE over $\Q(b)$,
  \[
    L[f_0]:=b(1-b^2)^2 f_0'''+(1-b^2)(2-7b^2)f_0''+b(9b^2-7)f_0'=4b^2-2,
  \]
  and is annihilated by the fourth-order homogeneous Fuchsian operator
  $\bigl((4b^2-2)\partial_b-8b\bigr)L$. In particular, $f_0(b)$ is D-finite.
\item \textup{(Baxter--IKMT XXZ spontaneous staggered magnetization.)}
  For $\Delta_{\mathrm{XXZ}}=\cosh\zeta>1$ and
  $Q=e^{-2\zeta}=e^{2\pi\ii\tau}\in(0,1)$, the spontaneous staggered
  magnetization of~\cite{baxter1973b,baxter1982,ikmt},
  \begin{equation}\label{eq:baxter-s0}
    y(Q):=s_0(Q)=\left(\prod_{n=1}^{\infty}\frac{1-Q^n}{1+Q^n}\right)^2
    =\frac{\eta(\tau)^4}{\eta(2\tau)^2}=\theta_4(Q)^2,
  \end{equation}
  has the unit circle $|Q|=1$ as an analytic natural boundary and satisfies the
  positive-real infinite-order vanishing asymptotic
  $s_0(e^{-2\zeta})\sim\frac{2\pi}{\zeta}e^{-\pi^2/(4\zeta)}$ as
  $\zeta\downarrow 0$. Nevertheless, $y(Q)$ satisfies the explicit third-order
  autonomous polynomial ADE~\eqref{eq:baxter-ade-intro} with
  $D=Q\frac{\dd}{\dd Q}$ and $W=2(Dy)^2-y\,D^2y$. In the physical anisotropy
  variable $\Delta:=\Delta_{\mathrm{XXZ}}=\cosh\zeta>1$, setting
  $A:=\Delta^2-1$ and $V:=2A(y')^2-y(\Delta y'+Ay'')$, $y(\Delta)$ obeys the
  explicit third-order polynomial ADE over $\Z[\Delta]$,
  \begin{equation}\label{eq:baxter-ade-Delta}
    A\bigl(yV'-6Vy'\bigr)^2 - 4V^2\bigl(y^6+4V\bigr)=0,
  \end{equation}
  whose leading $(y''')^2$ coefficient is $y^4(\Delta^2-1)^3$.
\end{enumerate}
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Setting $\zeta=\pi/2$ and $r=1/\sqrt{2}$ in Theorem~1 of~\cite{dckkmt}
  (and extending to $v\in(0,1)$ via Lemma~\ref{lem:ml-shift}) gives
  $f_0(b(v))=\log\sin(\pi v/2)+\int_0^\infty\frac{\sinh((1-v)\pi t)}{2t\cosh^2(\pi t/2)}\dd t$.
  Differentiating with respect to $v$, setting $w=\pi t/2$, and using
  $\int_0^\infty\frac{\cosh(\alpha w)}{\cosh^2 w}\dd w=\frac{\pi\alpha/2}{\sin(\pi\alpha/2)}$
  ($|\alpha|<2$) gives $\frac{\dd}{\dd v}f_0=\frac{\pi}{2}\cot(\pi v/2)-\frac{\pi(1-v)}{\sin(\pi v)}$.
  Converting to $b=\sin(\pi v/2)$ via $\frac{\dd v}{\dd b}=\frac{2}{\pi\sqrt{1-b^2}}$
  yields~\eqref{eq:6v-d0-deriv}. Rearranging gives
  $\frac{\dd}{\dd b}\bigl(b(1-b^2)f_0'(b)+b^2\bigr)=\frac{2}{\pi}(1-b^2)^{-1/2}$,
  which is annihilated by $(1-b^2)\frac{\dd}{\dd b}-b$; expanding produces
  $L[f_0]=4b^2-2$, whose finite singularities $0,\pm 1$ and $\infty$ are
  regular. Applying $(4b^2-2)\partial_b-8b$ kills the right-hand side and
  introduces only regular singularities at $b=\pm 1/\sqrt{2}$.
\item Jacobi's triple product identity gives
  $\theta_4(Q)=\sum_{n\in\Z}(-1)^n Q^{n^2}=\prod_{n\ge 1}(1-Q^{2n})(1-Q^{2n-1})^2=\prod_{n\ge 1}\frac{1-Q^n}{1+Q^n}=\eta(\tau)^2/\eta(2\tau)$,
  proving~\eqref{eq:baxter-s0}. For the natural boundary, let $\xi$ be any
  odd-order root of unity of order $b$ (odd). The sequence
  $c_n:=(-1)^n\xi^{n^2}$ satisfies $c_{n+b}=-c_n$ (since $b$ is odd and
  $(n+b)^2\equiv n^2\pmod b$), so its $2b$-period average vanishes:
  $\sum_{r=0}^{2b-1}c_r=0$. Expanding $c_n$ in a finite Fourier series of
  period $2b$ (with zero constant mode) and applying Poisson summation gives
  $\theta_4(\xi e^{-t})=\sum_{n\in\Z}c_n e^{-tn^2}\to 0$ as $t\downarrow 0$.
  Since odd-order roots of unity are dense on $|Q|=1$, any analytic
  continuation of $y(Q)=\theta_4(Q)^2$ across an open arc of $|Q|=1$ would
  vanish on a dense subset of that arc and hence vanish identically,
  contradicting $y(0)=1$. At $Q=e^{-2\zeta}$ ($\xi=1$), Poisson summation
  yields $\theta_4(e^{-2\zeta})=\sqrt{\frac{\pi}{2\zeta}}\sum_{k\in\Z}e^{-\pi^2(k+1/2)^2/(2\zeta)}$,
  whose two leading terms $k=0,-1$ give
  $\theta_4(e^{-2\zeta})\sim\sqrt{\frac{2\pi}{\zeta}}e^{-\pi^2/(8\zeta)}$ and
  hence $s_0(e^{-2\zeta})\sim\frac{2\pi}{\zeta}e^{-\pi^2/(4\zeta)}$ as
  $\zeta\downarrow 0$.

  To derive~\eqref{eq:baxter-ade-intro}, set $z:=\theta_3(Q)^2$,
  $k^2:=1-y^2/z^2$, and $k'^2:=y^2/z^2$. Jacobi's nome derivative
  $D(k^2)=k^2k'^2 z^2$ and Legendre's Picard--Fuchs equation
  $\frac{\dd}{\dd(k^2)}\bigl(k^2(1-k^2)\frac{\dd K}{\dd(k^2)}\bigr)=\frac{1}{4}K$
  for $K(k)=\frac{\pi}{2}z$~\cite{borwein} translate (via $D=k^2k'^2 z^2\frac{\dd}{\dd(k^2)}$) into
  \begin{equation}\label{eq:jacobi-sys}
    \frac{Dz}{z}-\frac{Dy}{y}=\frac{1}{2}(z^2-y^2),\qquad
    \frac{zD^2 z-2(Dz)^2}{z^2}=\frac{1}{4}y^2(z^2-y^2).
  \end{equation}
  Applying $D$ to the first equation of~\eqref{eq:jacobi-sys}, substituting
  the second equation, and eliminating $Dz/z$ cancels the cross terms
  $(z^2-y^2)\frac{Dy}{y}$ identically, leaving
  $\frac{yD^2y-2(Dy)^2}{y^2}=\frac{1}{4}z^2(y^2-z^2)$. Thus
  $W:=2(Dy)^2-yD^2y=\frac{1}{4}y^2 z^2(z^2-y^2)=\frac{1}{4}y^2 z^2\theta_2(Q)^4>0$
  throughout $Q\in(0,1)$ (in particular $W=4Q-48Q^3+O(Q^4)\not\equiv 0$, so
  division by $W$ is valid). Setting $U:=4W/y^2=z^2(z^2-y^2)$, we have
  $D(z^2)=2z^2\frac{Dy}{y}+U$, whence
  $DU=(2z^2-y^2)(2z^2\frac{Dy}{y}+U)-2z^2yDy=4U\frac{Dy}{y}+(2z^2-y^2)U$.
  Dividing by $U$ gives $2z^2-y^2=\frac{DU}{U}-4\frac{Dy}{y}=\frac{DW}{W}-6\frac{Dy}{y}$,
  and squaring via $(2z^2-y^2)^2=y^4+4U=y^4+16W/y^2$ yields~\eqref{eq:baxter-ade-intro}.

  Finally, for $\Delta=\frac{1}{2}(Q^{1/2}+Q^{-1/2})>1$,
  $D(\Delta)=-\frac{1}{2}\sqrt{\Delta^2-1}$, so
  $D=-\frac{1}{2}\sqrt{A}\,\partial_\Delta$ ($A=\Delta^2-1$). Hence
  $W=\frac{1}{4}V$ with $V=2A(y')^2-y(\Delta y'+Ay'')$, and
  $yDW-6WDy=-\frac{1}{8}\sqrt{A}(yV'-6Vy')$. Substituting into~\eqref{eq:baxter-ade-intro}
  and multiplying by $64$ yields~\eqref{eq:baxter-ade-Delta}, whose coefficient
  of $(y''')^2$ is $A(-A y^2)^2=y^4(\Delta^2-1)^3$.
\end{enumerate}
\end{proof}

\section{Magnetic-Field 2D Ising Model}\label{sec:ising}

\subsection{Low-Temperature Droplet Expansion and Koteck\'y--Preiss Convergence}
By $\Z_2$ symmetry $h\mapsto -h$ (which leaves $p$ and $\chi$ unchanged and
negates $M$), assume $h>0$. Set $K=\beta J>0$, $H=\beta h>0$,
$u:=e^{-4K}\in(0,1)$, and $z:=e^{-2H}\in(0,1)$. On a finite rectangular box
$\Lambda\subset\Z^2$ with plus boundary spins (including all internal edges
$E_\Lambda$ and boundary edges $\partial_e\Lambda$), the all-plus ground-state
Boltzmann weight is $\exp\{K(|E_\Lambda|+|\partial_e\Lambda|)+H|\Lambda|\}
=\exp\{(2K+H)|\Lambda|+\frac{K}{2}|\partial_e\Lambda|\}$, and the reduced
partition function
\[
  P_\Lambda(u,z):=\frac{Z_\Lambda^+(K,H)}{\exp\{K(|E_\Lambda|+|\partial_e\Lambda|)+H|\Lambda|\}}
\]
is the hard-core gas of \emph{droplets} $\gamma\subset\Lambda$ (finite nonempty
nearest-neighbor connected subsets of reversed spins), each of area
$|\gamma|\ge 1$, even edge-perimeter $|\partial_e\gamma|=2m(\gamma)$
($m(\gamma)\ge 2$), and weight $w(\gamma):=u^{m(\gamma)}z^{|\gamma|}$, with
incompatibility $\gamma\not\sim\gamma'$ iff $\dist_{\ell^1}(\gamma,\gamma')\le 1$.
Its Mayer expansion is
\begin{equation}\label{eq:mayer-lt}
  \log P_\Lambda(u,z)
  =\sum_{k=1}^{\infty}\frac{1}{k!}
   \sum_{\gamma_1,\dots,\gamma_k\subseteq\Lambda}
   \varphi^T(\gamma_1,\dots,\gamma_k)\prod_{i=1}^{k}w(\gamma_i),
\end{equation}
where $\varphi^T(\gamma_1,\dots,\gamma_k)=\sum_G\prod_{\{i,j\}\in G}(-1)$ sums
over connected graphs $G$ on $\{1,\dots,k\}$ with edges among incompatible
pairs (repeated droplets allowed).

\begin{lemma}[Bidisk Holomorphy via Koteck\'y--Preiss]\label{lem:kp-lt}
Along increasing rectangular boxes $\Lambda\nearrow\Z^2$ (or any van Hove
sequence), the normalized cluster expansion $|\Lambda|^{-1}\log P_\Lambda(u,z)$
converges uniformly on compact subsets of the bidisk
$\D_{1/100}\times\D_{1/100}=\{(u,z)\in\C^2:|u|<\frac{1}{100},\,|z|<\frac{1}{100}\}$
to a jointly holomorphic function
\begin{equation}\label{eq:phi-double}
  \Phi(u,z)=\sum_{m=2}^{\infty}\sum_{n=1}^{\lfloor m^2/4\rfloor} c_{m,n}\,u^m z^n,
  \qquad c_{m,n}\in\Q.
\end{equation}
Moreover, for $(u,z)\in(0,\frac{1}{100})^2$,
\begin{equation}\label{eq:pMX-id}
  p(K,H)=2K+H+\Phi(u,z),\quad
  M(K,H)=1-2z\partial_z\Phi(u,z),\quad
  X(K,H)=4(z\partial_z)^2\Phi(u,z),
\end{equation}
and $X(K,H)=\sum_{x\in\Z^2}(\langle\sigma_0\sigma_x\rangle_{K,H}-\langle\sigma_0\rangle_{K,H}^2)$.
\end{lemma}

\begin{proof}
We verify the Koteck\'y--Preiss criterion~\cite{kp1986} with
$a(\gamma):=|\gamma|$. Every droplet $\gamma\ni 0$ of size $n$ admits a
spanning-tree depth-first traversal of $2n-2$ steps of at most $4$ directions
each, so the number of droplets $\gamma\ni 0$ with $|\gamma|=n$ is at most
$4^{2n-2}\le 16^n$. For any fixed droplet $\gamma_0$, at most $5|\gamma_0|$
sites lie at $\ell^1$-distance $\le 1$ from $\gamma_0$. Since $m(\gamma)\ge 2$,
on $|u|\le\frac{1}{100}, |z|\le\frac{1}{100}$ we have
\begin{align*}
  \sum_{\gamma\not\sim\gamma_0}|w(\gamma)|e^{a(\gamma)}
  &\le 5|\gamma_0|\sum_{\gamma\ni 0}|u|^{m(\gamma)}(|z|e)^{|\gamma|}
   \le 5|\gamma_0|\cdot|u|^2\sum_{n=1}^{\infty}(16e|z|)^n\\
  &\le 5|\gamma_0|\cdot 10^{-4}\frac{16e/100}{1-16e/100}
   < |\gamma_0|=a(\gamma_0).
\end{align*}
By~\cite{kp1986} (see~\cite[Ch.~5]{fv}), the rooted cluster sum converges
absolutely and uniformly on $\D_{1/100}\times\D_{1/100}$. Along a van Hove
sequence $\Lambda\nearrow\Z^2$, for every fixed cluster shape $\Gamma$,
$|\Lambda|^{-1}\#\{x\in\Z^2:x+\supp\Gamma\subset\Lambda\}\to 1$, while the
surface ground-state term $\frac{K}{2}|\partial_e\Lambda|/|\Lambda|\to 0$.
Dominated convergence using the rooted KP bound yields uniform convergence of
$|\Lambda|^{-1}\log P_\Lambda(u,z)$ on compact subsets of
$\D_{1/100}\times\D_{1/100}$ to the jointly holomorphic function
$\Phi(u,z)=\sum_{m,n}c_{m,n}u^m z^n$, with $c_{m,n}\in\Q$ and
$n\le\lfloor m^2/4\rfloor$ (Lemma~\ref{lem:isop}).

By Ott's analyticity theorem~\cite[Cor.~1.4]{ott2020} (together with
Lee--Yang~\cite{leeyang} and Lebowitz--Martin-L\"of~\cite{lml}), $p(K,H)$ is
jointly real-analytic on $(0,\infty)\times(\R\setminus\{0\})$ and agrees on
$(0,\frac{1}{100})^2$ with $2K+H+\Phi(u,z)$, giving the first two identities
of~\eqref{eq:pMX-id} via $\partial_H=-2z\partial_z$. To identify
$X(K,H)=\partial_H^2 p(K,H)$ with $\sum_{x\in\Z^2}\langle\sigma_0;\sigma_x\rangle_{K,H}$
for $H>0$, increase the field by $\varepsilon>0$ on a finite set $\Lambda$:
Griffiths monotonicity and the GHS inequality~\cite{ghs1970} give
$\varepsilon^{-1}(M_{\Lambda,\varepsilon}-M(H))\le\sum_{x\in\Lambda}\langle\sigma_0;\sigma_x\rangle_{K,H}$;
taking $\Lambda\nearrow\Z^2$ then $\varepsilon\downarrow 0$ yields
$\partial_H M\le\sum_x\langle\sigma_0;\sigma_x\rangle_{K,H}$, while comparing
the finite-support increase with a uniform field increase and differentiating
at $\varepsilon=0$ yields the reverse inequality (alternatively, exponential
clustering~\cite{ott2020} justifies termwise differentiation directly).
\end{proof}

\subsection{Discrete Isoperimetric Extremality of Square Droplets}

\begin{lemma}[Discrete Isoperimetric Bound and Square Extremality]\label{lem:isop}
Let $\Gamma=(\gamma_1,\dots,\gamma_k)$ be any $k$-tuple of droplets on $\Z^2$
with total half-perimeter $m(\Gamma)=\sum_{i=1}^k m(\gamma_i)$ and total area
$n(\Gamma)=\sum_{i=1}^k|\gamma_i|$.
\begin{enumerate}
\item For every single droplet $\gamma$ ($k=1$),
  $|\gamma|\le\lfloor m(\gamma)^2/4\rfloor$. For $m(\gamma)=2r$ ($r\ge 1$),
  equality $|\gamma|=r^2$ holds if and only if $\gamma$ is a translate of the
  $r\times r$ square $[0,r-1]^2$.
\item For every multi-droplet tuple ($k\ge 2$),
  \[
    n(\Gamma)\le \frac{m(\Gamma)^2}{4}-m(\Gamma)+2.
  \]
  In particular, for every $r\ge 1$, no tuple with $k\ge 2$ attains
  $(m(\Gamma),n(\Gamma))=(2r,r^2)$.
\item Consequently, $c_{m,n}=0$ whenever $n>\lfloor m^2/4\rfloor$ (so every
  term with $m\le 2r-1$ has $n\le r^2-r$, leaving an area gap of at least $r$,
  attained for every $r\ge 2$ by the $r\times(r-1)$ rectangle), and for every
  $r\ge 1$:
  \begin{equation}\label{eq:square-coeffs}
    [u^{2r}z^{r^2}]\Phi(u,z)=1,\qquad
    [u^{2r}z^{r^2}]M(u,z)=-2r^2,\qquad
    [u^{2r}z^{r^2}]X(u,z)=4r^4.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\begin{enumerate}
\item Let $W$ (resp.\ $H$) be the number of columns (resp.\ rows) of $\Z^2$
  intersecting $\gamma$. Each occupied column contributes at least~$2$ vertical
  boundary edges and each occupied row at least~$2$ horizontal boundary edges,
  so $2m(\gamma)=|\partial_e\gamma|\ge 2(W+H)$, giving
  $|\gamma|\le WH\le\lfloor(W+H)^2/4\rfloor\le\lfloor m(\gamma)^2/4\rfloor$.
  When $m(\gamma)=2r$, equality $|\gamma|=r^2$ forces $W=H=r$,
  $\gamma=A\times B$ (full Cartesian product of its $r$ occupied columns $A$
  and $r$ occupied rows $B$), and $|\partial_e\gamma|=2(W+H)$, which requires
  every occupied row and column to be a single contiguous interval (any gap
  adds at least two boundary edges). Thus $A$ and $B$ are contiguous intervals
  of length~$r$, so $\gamma$ is a translate of $[0,r-1]^2$.
\item Since $m_i:=m(\gamma_i)\ge 2$ and $\sum_{i=1}^k m_i=M:=m(\Gamma)$,
  convexity of $t\mapsto t^2$ on $[2,\infty)$ gives for $k\ge 2$:
  \[
    \sum_{i=1}^k m_i^2 \le (M-2(k-1))^2+4(k-1)
    =(M-2)^2+4-4(k-2)(M-k-1)\le M^2-4M+8,
  \]
  since $M\ge 2k\ge k+1$. Dividing by~$4$ and applying Part~(1) gives
  $n(\Gamma)\le M^2/4-M+2$. For $M=2r$, $k\ge 2$ is impossible at $r=1$ (as
  $M\ge 4$), and $r^2-2r+2<r^2$ for all $r\ge 2$.
\item Parts~(1)--(2) give $n(\Gamma)\le\lfloor m(\Gamma)^2/4\rfloor$ and
  $\lfloor(2r-1)^2/4\rfloor=r^2-r$. At $(m,n)=(2r,r^2)$, the unique
  contributing Mayer cluster translation class is the singleton $r\times r$
  square ($\varphi^T=1$, multiplicity~$1$ per site), yielding $c_{2r,r^2}=1$
  and~\eqref{eq:square-coeffs}.
\end{enumerate}
\end{proof}

Exact finite-lattice computation through $u^6$ gives the infinite-volume bulk
polynomials
\begin{align*}
  [u^2]\Phi&=z,\qquad [u^3]\Phi=2z^2,\qquad
  [u^4]\Phi=-\tfrac{5}{2}z^2+6z^3+z^4,\\
  [u^5]\Phi&=-16z^3+18z^4+8z^5+2z^6,\\
  [u^6]\Phi&=\tfrac{31}{3}z^3-85z^4+43z^5+40z^6+22z^7+6z^8+z^9,
\end{align*}
whose extremal terms are $u^2z, u^4z^4, u^6z^9$, and which, evaluated
coefficientwise at $z=1$ through $u^6$, match the classical low-temperature
zero-field expansions of Onsager, Yang, and Sykes et al.~\cite{sykeslt}.

\subsection{Fixed Physical Field \texorpdfstring{$h\ne 0$}{h != 0} at Irrational Ratio: Proof of Theorem~\ref{thm:ising}(1)}
Fix $J>0$ and $h>0$ with $a:=h/(2J)\notin\Q$. Along the physical ray
$K=\beta J$, $H=\beta h=2aK$, we have $u=e^{-4\beta J}$ and
$z=e^{-2\beta h}=u^a$, which lie in $(0,\frac{1}{100})^2$ for all
$\beta>\beta_0(J,h):=\max(\frac{\log 100}{4J},\frac{\log 100}{2h})$. Let
$F(u,z)$ be any one of $\Phi(u,z)$, $M(u,z)-1=-2z\partial_z\Phi(u,z)$, or
$X(u,z)=4(z\partial_z)^2\Phi(u,z)$ on $\D_{1/100}\times\D_{1/100}$, so
\[
  F(u,z)=\sum_{m=2}^{\infty}\sum_{n=1}^{\lfloor m^2/4\rfloor}A_{m,n}\,u^m z^n,
  \qquad A_{2r,r^2}\ne 0 \quad(\forall r\ge 1),
\]
and let $f_{\mathrm{phys}}(\beta)$ be the corresponding physical observable
($p$, $M$, or $\chi$) on $(0,\infty)$, which is real-analytic on all of
$(0,\infty)$ by Ott's theorem~\cite[Cor.~1.4]{ott2020}.

Suppose for contradiction that $f_{\mathrm{phys}}\in\FDA(I)$ on some nonempty
open interval $I\subset(0,\infty)$. By Lemma~\ref{lem:fda-closure}(1),
$f_{\mathrm{phys}}$ obeys a nontrivial polynomial ADE over $\C(\beta)$ on $I$;
clearing denominators in $\beta$ yields a nonzero polynomial identity
$Q(\beta,f_{\mathrm{phys}},f_{\mathrm{phys}}',\dots,f_{\mathrm{phys}}^{(N)})\equiv 0$
on $I$ with $Q\in\C[\beta,Y_0,\dots,Y_N]\setminus\{0\}$. Because
$f_{\mathrm{phys}}$ is real-analytic on the connected interval $(0,\infty)$,
this identity extends analytically to all of $(0,\infty)$ and restricts to
$(\beta_0,\infty)$. Subtracting $(2J+h)\beta$ or $1$ or dividing by $\beta$
shows via Lemma~\ref{lem:fda-closure} that $f(\beta):=F(e^{-4\beta J},e^{-2\beta h})$
lies in $\FDA((\beta_0,\infty))$.

Introduce the derivation $D:=-\frac{1}{4J}\frac{\dd}{\dd\beta}=u\frac{\dd}{\dd u}$,
so $D(\beta)=-\frac{1}{4J}\in\C$ and $\trdeg_\C\C(\beta)=1$. By
Lemma~\ref{lem:autonomous}, there exist $M\ge 0$ and a nonzero
constant-coefficient polynomial $P\in\C[Y_0,\dots,Y_M]\setminus\{0\}$ such that
$P(f,Df,\dots,D^M f)\equiv 0$ on $(\beta_0,\infty)$. Choose $P$ (allowing $M$
to vary) of \emph{minimal total degree} $d\ge 1$ among all nonzero
constant-coefficient polynomials annihilating $(f,Df,\dots,D^M f)$ on
$(\beta_0,\infty)$.

Let $\mathcal{D}:=u\partial_u+a z\partial_z$ on $\C[[u,z]]$, and define the
holomorphic function on $\D_{1/100}\times\D_{1/100}$:
\[
  H(u,z):=P\bigl(F(u,z),\mathcal{D}F(u,z),\dots,\mathcal{D}^M F(u,z)\bigr)
  =\sum_{m,n\ge 0}B_{m,n}\,u^m z^n.
\]
Since $(\mathcal{D}^j F)(u,u^a)=D^j(F(u,u^a))$, we have
$H(u,u^a)=\sum_{m,n\ge 0}B_{m,n}u^{m+an}\equiv 0$ on $(0,u_0)$ where
$u_0:=\min(\frac{1}{100},(\frac{1}{100})^{1/a})>0$. We claim $B_{m,n}=0$ for
all $m,n\ge 0$. Otherwise the set
$\Lambda:=\{m+an : m,n\ge 0,\,B_{m,n}\ne 0\}\subset\R_{\ge 0}$ has no
accumulation points (as $a>0$) and attains a unique minimum
$\lambda_{\min}=m_\star+a n_\star$, with $(m_\star,n_\star)$ uniquely
determined by irrationality of $a$. Fix $0<\rho<u_0$; for $0<u\le\rho$, each
summand of $u^{-\lambda_{\min}}H(u,u^a)$ is dominated by
$|B_{m,n}|\rho^{m+an-\lambda_{\min}}$, which is summable by absolute
convergence of $H(\rho,\rho^a)$. Dominated convergence as $u\to 0^+$ then
forces $B_{m_\star,n_\star}=0$, a contradiction. Therefore
\begin{equation}\label{eq:bivar-ade}
  P\bigl(F(u,z),\mathcal{D}F(u,z),\dots,\mathcal{D}^M F(u,z)\bigr)\equiv 0
  \qquad\text{in }\C[[u,z]].
\end{equation}

Since $\deg P=d\ge 1$ in characteristic~$0$, some formal partial derivative
$\partial_{Y_j}P$ is nonzero of total degree at most $d-1$; by minimality of
$d$, its evaluation on $(f,Df,\dots,D^M f)$ cannot vanish identically on
$(\beta_0,\infty)$, so the bivariate series
$S_j(u,z):=(\partial_{Y_j}P)(F,\mathcal{D}F,\dots,\mathcal{D}^M F)\in\C[[u,z]]$
($0\le j\le M$) are not all zero. Let $m_0\ge 0$ be the minimal $u$-order
among $S_0,\dots,S_M$, write $S_j(u,z)=\sum_{m\ge m_0}s_{j,m}(z)u^m$, set
$n_0:=\max\{\deg_z s_{j,m_0} : s_{j,m_0}\not\equiv 0\}\ge 0$, and let
$\sigma_j:=[u^{m_0}z^{n_0}]S_j(u,z)$, so $(\sigma_0,\dots,\sigma_M)\ne 0$.

Split $Y_j:=\mathcal{D}^j F=Y_j^{\le m_0}+Y_j^{>m_0}$ at $u$-degree $m_0$. By
Taylor's formula for $P$,
\begin{equation}\label{eq:taylor-split}
  0 = P(Y^{\le m_0})
  + \sum_{j=0}^{M}\frac{\partial P}{\partial Y_j}(Y^{\le m_0})\,Y_j^{>m_0}
  + \sum_{|\beta|\ge 2}\frac{1}{\beta!}\frac{\partial^{|\beta|}P}{\partial Y^\beta}(Y^{\le m_0})\,(Y^{>m_0})^\beta.
\end{equation}
Fix any integer $r$ satisfying
\begin{equation}\label{eq:r-threshold}
  r > \max\!\left(\frac{(m_0+1)^2+1}{4},\; 2m_0,\; d\,m_0\right),
\end{equation}
and extract $[u^{m_0+2r}z^{n_0+r^2}]$ from~\eqref{eq:taylor-split}, recalling
that every monomial $u^{m_i}z^{n_i}$ in any $Y_j$ satisfies $m_i\ge 2$ and
$n_i\le m_i^2/4$ by Lemma~\ref{lem:isop}(3).

\smallskip
\noindent\emph{Part~1: $P(Y^{\le m_0})$.} Its $u$-degree is at most
$dm_0<2r+m_0$ by~\eqref{eq:r-threshold}, contributing~$0$.

\smallskip
\noindent\emph{Part~2: Nonlinear tail $|\beta|\ge 2$.} For any product of
$s\ge 2$ terms $(m_1,n_1),\dots,(m_s,n_s)$ with $\sum_{i=1}^s m_i=m_0+2r$,
relabel so $m_1=\max_i m_i$ and put $M_{\mathrm{rest}}:=\sum_{i=2}^s m_i$.
Because $|\beta|\ge 2$, at least two factors come from $Y^{>m_0}$ (each of
$u$-degree $\ge\max(2,m_0+1)\ge m_0+1$), so $M_{\mathrm{rest}}\ge m_0+1$.
\begin{itemize}
\item If $m_0+1\le M_{\mathrm{rest}}\le r$, convexity of
  $q(M):=(2r+m_0-M)^2+M^2$ on $[m_0+1,r]$ gives
  \[
    \sum_{i=1}^s n_i \le \frac{m_1^2+M_{\mathrm{rest}}^2}{4}
    \le \max\!\left(\frac{(2r-1)^2+(m_0+1)^2}{4},\,\frac{(r+m_0)^2+r^2}{4}\right)
    < r^2 \le n_0+r^2,
  \]
  using~\eqref{eq:r-threshold} (both $(2r-1)^2+(m_0+1)^2<4r^2$ and
  $(r+m_0)^2+r^2<\frac{13}{4}r^2<4r^2$).
\item If $M_{\mathrm{rest}}>r$, then every $m_i\le m_1<r+m_0$, so
  $\sum_{i=1}^s n_i\le\frac{1}{4}m_1(2r+m_0)<\frac{1}{4}(r+m_0)(2r+m_0)<\frac{15}{16}r^2<n_0+r^2$.
\end{itemize}
Thus the entire $|\beta|\ge 2$ tail contributes~$0$.

\smallskip
\noindent\emph{Part~3: Linear giant-droplet sum.} Since
$Y^{>m_0}\equiv 0\pmod{u^{m_0+1}}$, we have
$\frac{\partial P}{\partial Y_j}(Y^{\le m_0})\equiv S_j(u,z)\pmod{u^{m_0+1}}$,
so $\frac{\partial P}{\partial Y_j}(Y^{\le m_0})$ starts at $u^{m_0}s_{j,m_0}(z)$
and has $u$-degree at most $(d-1)m_0<r$. Every term of $u$-degree
$M_{\mathrm{rest}}\in[m_0+1,(d-1)m_0]$ in $\frac{\partial P}{\partial Y_j}(Y^{\le m_0})$
has $z$-degree at most $M_{\mathrm{rest}}^2/4$, so by the same convex bound
as Part~2 its product with $Y_j^{>m_0}$ at $u^{m_0+2r}$ has $z$-degree
strictly below $r^2\le n_0+r^2$.

The only surviving contributions to $[u^{m_0+2r}z^{n_0+r^2}]$ therefore pair
$u^{m_0}s_{j,m_0}(z)$ with $[u^{2r}]Y_j^{>m_0}$ ($2r>m_0$). Attaining
$z$-degree $n_0+r^2$ forces taking $z^{n_0}$ from $s_{j,m_0}$ and $z^{r^2}$
from $[u^{2r}]\mathcal{D}^j F$, giving
\[
  0 = [u^{m_0+2r}z^{n_0+r^2}]P(Y)
    = A_{2r,r^2}\sum_{j=0}^{M}\sigma_j(2r+a r^2)^j
\]
for every integer $r$ obeying~\eqref{eq:r-threshold}. Since $A_{2r,r^2}\ne 0$
and $(\sigma_0,\dots,\sigma_M)\ne 0$, the nonzero polynomial
$\sum_{j=0}^M\sigma_j T^j$ vanishes at infinitely many distinct points
$2r+ar^2$, a contradiction. This proves Theorem~\ref{thm:ising}(1). \qed

\subsection{High-Temperature Polynomial Specialization and All-\texorpdfstring{$H$}{H} Extension}

\begin{lemma}[High-Temperature Bidisk Holomorphy of $\Psi$ and $X$]\label{lem:ht-poly}
Set $v:=\tanh K$ and $t:=\tanh H$, and define the reduced interaction pressure
$\Psi(v,t):=p(K,H)-\log(2\cosh H)-2\log\cosh K$. Set $v_0:=1/1024$. Then
$\Psi(v,t)$ and the reduced susceptibility
$X(v,t)=1-t^2+\bigl((1-t^2)\partial_t\bigr)^2\Psi(v,t)$ extend to jointly
holomorphic functions on the open bidisk $\{(v,t)\in\C^2 : |v|<v_0,\,|t|<2\}$,
with expansions (uniformly convergent on compact subsets)
\begin{equation}\label{eq:ht-series}
  \Psi(v,t)=\sum_{m=1}^{\infty}P_m(t)\,v^m,\qquad
  X(v,t)=\sum_{m=0}^{\infty}Q_m(t)\,v^m,
\end{equation}
where $P_m(t),Q_m(t)\in\Q[t^2]$ satisfy $Q_0(t)=1-t^2$ and
$Q_m(t)=\bigl((1-t^2)\frac{\dd}{\dd t}\bigr)^2 P_m(t)$ ($m\ge 1$). Expanding
$v=\tanh K\in K\Q[[K^2]]$ gives $X(K,H)=\sum_{n=0}^{\infty}a_n(t)\,K^n$ with
$a_n(t)\in\Q[t^2]$, convergent on $\{|K|<\arctan v_0,\,|t|<2\}$.
\end{lemma}

\begin{proof}
On a finite box $\Lambda\subset\Z^2$ with edge set $E(\Lambda)$, writing
$e^{K\sigma_i\sigma_j}=\cosh K\,(1+v\sigma_i\sigma_j)$ and
$e^{H\sigma_i}=\cosh H\,(1+t\sigma_i)$ yields
\[
  \frac{Z_\Lambda(K,H)}{(2\cosh H)^{|\Lambda|}(\cosh K)^{|E(\Lambda)|}}
  =\sum_{A\subseteq E(\Lambda)} v^{|A|}\,t^{\odd(A)},
\]
where $\odd(A)$ is the even number of odd-degree vertices of $A$. Decomposing
$A$ into vertex-disjoint connected edge-components $\gamma$ with weights
$w_{\mathrm{ht}}(\gamma):=v^{|E(\gamma)|}t^{\odd(\gamma)}$ (incompatible when
sharing a vertex), doubling every edge of a connected $m$-edge subgraph
$\gamma\ni 0$ produces an Euler circuit starting at $0$ of length $2m$ that
uniquely determines $\gamma$; since $\Z^2$ has degree~$4$, at most $4^{2m}=16^m$
such subgraphs exist. Because $\odd(\gamma)\le|V(\gamma)|\le|E(\gamma)|+1$, on
the enlarged closed bidisk $|v|\le v_0=1/1024$, $|t|\le 9/4$ we have
$|w_{\mathrm{ht}}(\gamma)|e^{|V(\gamma)|}\le\frac{9e}{4}(\frac{9e}{4}|v|)^m$,
so for any fixed polymer $\gamma_0$ with $a(\gamma):=|V(\gamma)|$,
\[
  \sum_{\gamma\not\sim\gamma_0}|w_{\mathrm{ht}}(\gamma)|e^{a(\gamma)}
  \le |V(\gamma_0)|\cdot\frac{9e}{4}\sum_{m=1}^{\infty}\!\left(\frac{36e}{1024}\right)^m
  = |V(\gamma_0)|\cdot\frac{9e}{4}\frac{36e/1024}{1-36e/1024}
  < |V(\gamma_0)|=a(\gamma_0).
\]
By Koteck\'y--Preiss~\cite{kp1986} (and box-boundary vanishing of
$|E(\Lambda)|/|\Lambda|-2\to 0$), $\Psi(v,t)$ is jointly holomorphic on
$\{|v|<v_0,|t|<9/4\}$ with $P_m(t)\in\Q[t^2]$. By Cauchy's estimates on
$\{|v|<v_0,|t|<2\}$ (strictly inside $|t|<9/4$), applying
$\partial_H^2=((1-t^2)\partial_t)^2$ term-by-term gives holomorphy of
$X(v,t)$ on $\{|v|<v_0,|t|<2\}$ with $Q_m(t)\in\Q[t^2]$. Finally, for
complex $K$ with $|K|<\arctan v_0<\frac{\pi}{2}$,
$|\tanh K|\le\tan|K|<v_0$, yielding convergence of $\sum a_n(t)K^n$.
\end{proof}

Explicit finite-lattice evaluation through order~$4$ gives
\begin{align*}
  Q_0(t)=a_0(t)&=1-t^2,\\
  Q_1(t)=a_1(t)&=4(1-t^2)(1-3t^2),\\
  Q_2(t)=a_2(t)&=4(1-t^2)(35t^4-30t^2+3),\\
  Q_3(t)&=4(1-t^2)(-406t^6+570t^4-195t^2+9),\\
  a_3(t)&=\tfrac{8}{3}(1-t^2)(-609t^6+855t^4-291t^2+13),\\
  Q_4(t)&=4(1-t^2)(4689t^8-9170t^6+5530t^4-1026t^2+25),\\
  a_4(t)&=Q_4(t)-\tfrac{2}{3}Q_2(t),
\end{align*}
with $Q_m(0)=(1,4,12,36,100,\dots)$ matching~\cite{sykes}.

\begin{proposition}[Polynomial-Coefficient Specialization; cf.~\cite{lt1}]\label{prop:spec}
Let $F(v,t)=\sum_{m=0}^{\infty}Q_m(t)\,v^m\in\Q[t][[v]]$ have polynomial
coefficients in $t$ over $\Q$. If $F(v,0)\in\Q[[v]]$ is D-transcendental over
$\C(v)$, then for every $t_0\in\C\setminus\Qbar$, the specialized series
$F(v,t_0)\in\C[[v]]$ is D-transcendental over $\C(v)$.
\end{proposition}

\begin{proof}
This adapts the finite-minor argument of~\cite[Suppl.\ eqs.\ (S17)--(S18)]{lt1}
to specialization at $t=0$. Suppose $f_{t_0}(v):=F(v,t_0)$ satisfies a
nontrivial ADE over $\C$ of order $\le m$, $Y$-degree $\le d\ge 1$, and
$v$-degree $\le e\ge 0$, supported on the finite set $\mathcal{M}$ of
monomials $\mu=v^k Y_0^{\alpha_0}\cdots Y_m^{\alpha_m}$ ($0\le k\le e$,
$\sum\alpha_j\le d$, $R:=|\mathcal{M}|$). Expanding each
$\mu(v,F(v,t),\dots,\partial_v^m F(v,t))=\sum_{n=0}^{\infty}C_{n,\mu}(t)v^n$
gives an $\infty\times R$ matrix $M(t)=(C_{n,\mu}(t))$ with entries in $\Q[t]$.
By D-transcendence of $F(v,0)$, the $R$ columns of $M(0)$ are linearly
independent over $\C$, so some $R\times R$ minor $D(t)\in\Q[t]$ satisfies
$D(0)\ne 0$ and is therefore a nonzero polynomial in $\Q[t]$. Since
$\operatorname{rank}_\C M(t_0)<R$, every $R\times R$ minor vanishes at $t_0$,
giving $D(t_0)=0$ and hence $t_0\in\Qbar$, contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ising}(2)]
By Theorem~1 of~\cite{h-iso}, the high-temperature zero-field susceptibility
$X(s)$ is D-transcendental over $\C(s)$ where $s=\sinh(2K)=2v/(1-v^2)$, so
$X(v,0)$ is D-transcendental over $\C(v)$ by Lemma~\ref{lem:fda-closure}(2).
For any fixed $H\in\R\setminus\{0\}$ with $t=\tanh H\notin\Qbar$, if
$\chi(K,H)\in\FDA(I)$ on a nonempty open interval $I\subset(0,\infty)$, then
by Lemma~\ref{lem:fda-closure}(1) and analyticity on $(0,\infty)$~\cite{ott2020},
clearing denominators in $K$ continues the ADE from $I$ to $(0,\infty)$ and
hence to $(0,\arctan v_0)$, so $X(v,t)\in\FDA((0,v_0))$ by
Lemma~\ref{lem:fda-closure}(2), contradicting Lemma~\ref{lem:ht-poly} and
Proposition~\ref{prop:spec}. Finally, if $H\in\Qbar\cap\R^\times$, then
$e^{2H}$ is transcendental by Lindemann--Weierstrass, and so is
$t=\tanh H=(e^{2H}-1)/(e^{2H}+1)$ (since $e^{2H}=(1+t)/(1-t)$).
\end{proof}

\begin{corollary}[Extension to Every Real Fixed Dimensionless Field $H\ne 0$ via~\cite{lt1,lt2}]\label{cor:all-H}
Combining the low-temperature results of Luo and Tian~\cite{lt1,lt2} with
$X(K,H)=4(z\partial_z)^2\Phi(u,z)$, the reduced susceptibility $K\mapsto X(K,H)$
(and $\chi(K,H)$) is D-transcendental over $\FDA(I)$ on every nonempty open
interval $I\subset(0,\infty)$ for \emph{every} real $H\ne 0$ (including the
countable set with $\tanh H\in\Qbar$).
\end{corollary}

\begin{proof}
By symmetry assume $H>0$ and set $\alpha:=e^{-2H}\in(0,1)$. Note
$\tanh H=(1-\alpha)/(1+\alpha)\in\Qbar\iff\alpha\in\Qbar$; if
$\alpha\notin\Qbar$, Theorem~\ref{thm:ising}(2) already applies. Assume
$\alpha\in\Qbar\cap(0,1)$. By~\cite[Suppl.\ \S S1]{lt1} (see also~\cite{lt2}),
$\Phi(u,z)=\sum_{m\ge 2}L_m(z)u^m$ is jointly holomorphic in $(u,z)$ on a
neighborhood of $(0,\alpha)$ for \emph{every} $\alpha\in(0,1)$ (so
$X(u,\alpha)=4(z\partial_z)^2\Phi(u,\alpha)=4\sum_{m\ge 2}(z\partial_z)^2 L_m(\alpha)\,u^m$
converges near $u=0$), $m L_m(z)\in\Z[z]$ for every $m\ge 2$ (\cite{lt1}), and
the reversed polynomials $F_r(t):=t^{r^2}L_{2r}(1/t)$ converge uniformly on
every disk $|t|\le\rho<1$ to a zero-free holomorphic function $\mathcal{A}(t)$
on $|t|<1$ (\cite[Prop.~2 and eq.~(57)]{lt2}). Differentiating
$L_{2r}(b)=b^{r^2}F_r(1/b)$ twice via $b\partial_b=-t\partial_t$ ($t=1/b$,
$N:=r^2$) yields
\[
  (b\partial_b)^2 L_{2r}(b)
  =b^N\bigl[N^2 F_r(t)-(2N-1)t F_r'(t)+t^2 F_r''(t)\bigr].
\]
By locally uniform convergence of $F_r\to\mathcal{A}$ and Cauchy's estimates,
$F_r'\to\mathcal{A}'$ and $F_r''\to\mathcal{A}''$ uniformly on $|t|\le\rho<1$,
giving for every complex $b$ with $|b|>1$:
\begin{equation}\label{eq:L2r-d2}
  (b\partial_b)^2 L_{2r}(b)=r^4 b^{r^2}\bigl[\mathcal{A}(1/b)+o(1)\bigr]
  \qquad (r\to\infty).
\end{equation}
If $X(u,\alpha)\in\Q(\alpha)[[u]]$ satisfied a nontrivial ADE over $\C(u)$,
the finite-column linear system defining the ADE coefficients has entries in
$\Q(\alpha)$ and therefore admits a nonzero solution over $\Q(\alpha)$
(\cite[Suppl.\ \S S2]{lt1}), descending the ADE to $\Q(\alpha)(u)$. Now split
according to whether $\alpha$ is an algebraic integer:
\begin{itemize}
\item \emph{Case 1: $\alpha\in(0,1)$ is an algebraic integer.} Since
  $0<\alpha<1$, $\alpha$ has a complex Galois conjugate $b$ with $|b|>1$.
  Applying the field embedding $\alpha\mapsto b$ to the $\Q(\alpha)(u)$-ADE
  produces an ADE for the conjugated series
  $4\sum_{m\ge 2}(z\partial_z)^2 L_m(b)\,u^m$, whose coefficient growth
  $\log|4(b\partial_b)^2 L_{2r}(b)|=r^2\log|b|+O(\log r)$ from~\eqref{eq:L2r-d2}
  violates Maillet's growth bound ($O(r\log r)$) exactly as in~\cite{lt2}.
\item \emph{Case 2: $\alpha\in\Qbar\cap(0,1)$ is not an algebraic integer.}
  Choose a finite place $\nu$ of $\Q(\alpha)$ (with residue characteristic
  $p_\nu$) such that $a_\nu:=-\nu(\alpha)>0$, and write $N:=r^2$. By
  Lemma~\ref{lem:isop}(2), every multi-droplet cluster ($k\ge 2$) at
  half-perimeter $2r$ has area at most $N-2r+2$, so every coefficient
  $c_{2r,n}$ with $N-2r+2<n\le N$ counts solely single droplets ($\varphi^T=1$)
  and therefore lies in $\Z$, while $2r c_{2r,n}\in\Z$ for all $n$~\cite{lt1}.
  For any $r$ with $p_\nu\nmid r$, $\nu(r)=0$, so the leading term
  $4r^4\alpha^N$ of $[u^{2r}]X(u,\alpha)=4\sum_{n\le N}n^2 c_{2r,n}\alpha^n$
  has valuation $\nu(4)-a_\nu N$, whereas every lower term ($n<N$) has
  valuation excess over the leading term at least
  \[
    \begin{cases}
      a_\nu(N-n), & N-2r+2<n<N,\\
      a_\nu(N-n)-\nu(2), & n\le N-2r+2.
    \end{cases}
  \]
  Both excesses are strictly positive once $a_\nu(2r-2)>\nu(2)$ (including in
  characteristic~$2$ and at ramified places). Hence
  $\nu\bigl([u^{2r}]X(u,\alpha)\bigr)=\nu(4)-a_\nu r^2$ for all sufficiently
  large $r$ coprime to $p_\nu$, violating the linear-in-$m$ valuation lower
  bound for D-algebraic power series (\cite[Suppl.\ eq.~(S11)]{lt1}).
\end{itemize}
Analytic continuation from any open interval $I\subset(0,\infty)$ to small
$u>0$ via Ott's theorem~\cite{ott2020} completes the proof.
\end{proof}

\section{Generic Local-Observable AQFT Differential Transcendence}\label{sec:aqft}

\subsection{Baire-Category Decomposition and Confluent Cauchy Jet Surjectivity}
Let $\B$, $\iota:\B\to\HH$, $\HH_0=\overline{\iota(\B)}$, $P^2$, and
$I=(s_1,s_2)\subset(0,\infty)$ satisfy the hypotheses of Theorem~\ref{thm:aqft}.
Write $G_A(z):=G_{\iota(A)}(z)=\langle\iota(A),(P^2-z)^{-1}\iota(A)\rangle$.
For every fixed $z\in\C\setminus[0,\infty)$ and $k\ge 0$,
\begin{equation}\label{eq:GA-deriv}
  G_A^{(k)}(z)=k!\,\langle\iota(A),(P^2-z)^{-(k+1)}\iota(A)\rangle,
\end{equation}
and the explicit estimate
\[
  |G_A^{(k)}(z)-G_B^{(k)}(z)|
  \le \frac{k!\,\|\iota\|^2(\|A\|+\|B\|)\|A-B\|}{\dist(z,[0,\infty))^{k+1}}
\]
shows that $A\mapsto G_A^{(k)}(z)$ is continuous on $\B$.

For each triple $(m,d,e)\in\Z_{\ge 0}\times\Z_{\ge 1}\times\Z_{\ge 0}$, let
$\II_{m,d,e}$ be the finite set of monomials
$\mu=z^b Y_0^{\alpha_0}\cdots Y_m^{\alpha_m}$ with $0\le b\le e$ and
$|\alpha|\le d$, let $K:=|\II_{m,d,e}|$, and let
$S_{m,d,e}:=\{c\in\C^K : \max_{\mu}|c_\mu|=1\}$ be the compact unit
$\ell^\infty$-sphere. Define
\[
  \EE_{m,d,e}:=\Bigl\{A\in\B : \exists\, c\in S_{m,d,e}\text{ such that }
  \sum_{\mu\in\II_{m,d,e}}c_\mu\,\mu\bigl(z,G_A(z),\dots,G_A^{(m)}(z)\bigr)\equiv 0
  \text{ on }\C\setminus[0,\infty)\Bigr\}.
\]
By Lemma~\ref{lem:fda-closure}(1),
$\B\setminus\B_{\mathrm{DT}}=\bigcup_{m\ge 0,\,d\ge 1,\,e\ge 0}\EE_{m,d,e}$.

\begin{lemma}[Closedness of $\EE_{m,d,e}$]\label{lem:E-closed}
For every $(m,d,e)\in\Z_{\ge 0}\times\Z_{\ge 1}\times\Z_{\ge 0}$, the set
$\EE_{m,d,e}$ is closed in $\B$.
\end{lemma}

\begin{proof}
If $A_n\in\EE_{m,d,e}$ converges in $\B$ to $A$ with annihilating vectors
$c^{(n)}\in S_{m,d,e}$, compactness of $S_{m,d,e}$ yields a subsequence
$c^{(n_j)}\to c\in S_{m,d,e}$ independent of $z$. By continuity
of~\eqref{eq:GA-deriv}, taking $j\to\infty$ at each $z\in\C\setminus[0,\infty)$
gives $\sum_\mu c_\mu\mu(z,G_A(z),\dots,G_A^{(m)}(z))=0$, so $A\in\EE_{m,d,e}$.
\end{proof}

\begin{lemma}[Invertibility of Confluent Cauchy Matrices]\label{lem:confluent-cauchy}
Let $m\ge 0$, $K\ge 1$, $N:=(m+1)K$, let $z_1,\dots,z_K\in(-\infty,0)$ be
pairwise distinct, and let $\lambda_1,\dots,\lambda_N\in(0,\infty)$ be pairwise
distinct. Then the $N\times N$ real matrix $\Phi$ with entries
$\Phi_{(\ell,k),r}:=k!/(\lambda_r-z_\ell)^{k+1}$
($1\le\ell\le K$, $0\le k\le m$, $1\le r\le N$) is invertible. Consequently,
for $R_{\lambda,w}(z):=\sum_{r=1}^N\frac{w_r}{\lambda_r-z}$, the linear map
$w\mapsto\bigl(R_{\lambda,w}^{(k)}(z_\ell)\bigr)_{\ell,k}$ sends $\R_{>0}^N$
onto a nonempty open cone $U\subset\R^{(m+1)K}$.
\end{lemma}

\begin{proof}
If $c=(c_{\ell,k})\in\C^N$ satisfies $c^\top\Phi=0$, then the rational function
$Q(\lambda):=\sum_{\ell=1}^K\sum_{k=0}^m\frac{k!c_{\ell,k}}{(\lambda-z_\ell)^{k+1}}
=p(\lambda)/\prod_{\ell=1}^K(\lambda-z_\ell)^{m+1}$ has numerator degree at
most $K(m+1)-1=N-1$ yet vanishes at the $N$ distinct points
$\lambda_1,\dots,\lambda_N$. Hence $p\equiv 0$, $Q\equiv 0$, and uniqueness of
partial fractions forces $c=0$. Thus $\Phi:\R^N\to\R^{(m+1)K}$ is a linear
isomorphism and maps the open cone $\R_{>0}^N$ onto an open cone $U$.
\end{proof}

\begin{lemma}[Nonvanishing of the Monomial-Evaluation Determinant]\label{lem:kronecker-det}
Fix $(m,d,e)\in\Z_{\ge 0}\times\Z_{\ge 1}\times\Z_{\ge 0}$, let
$K=|\II_{m,d,e}|$, and let $z_1,\dots,z_K\in(-\infty,0)$ be pairwise distinct.
For any fixed ordering of the columns $\II_{m,d,e}$, the polynomial
\[
  \widetilde{\Delta}(\mathbf{y})
  :=\det\Bigl(\mu\bigl(z_\ell,y^{(\ell)}_0,\dots,y^{(\ell)}_m\bigr)\Bigr)_{1\le\ell\le K,\,\mu\in\II_{m,d,e}}
\]
on $\mathbf{y}=(y^{(1)},\dots,y^{(K)})\in(\R^{m+1})^K$ is not identically zero.
\end{lemma}

\begin{proof}
Let $\mathcal{A}_{m,d}:=\{\alpha\in\Z_{\ge 0}^{m+1} : |\alpha|\le d\}$ and
$M_Y:=|\mathcal{A}_{m,d}|$, so $K=(e+1)M_Y$. Partition $z_1,\dots,z_K$ into
$M_Y$ blocks $z_{\beta,0},\dots,z_{\beta,e}$ ($\beta\in\mathcal{A}_{m,d}$).
Because the $M_Y$ monomials $\{Y^\alpha : \alpha\in\mathcal{A}_{m,d}\}$ are
linearly independent on $\R^{m+1}$, choose $p_\beta\in\R^{m+1}$ such that
$A:=(p_\beta^\alpha)_{\beta,\alpha}$ is invertible. Setting
$y^{(\beta,j)}:=p_\beta$ and ordering rows by $(\beta,j)$ and columns by
$(\alpha,b)$ (which changes $\widetilde{\Delta}$ at most by a sign $\pm 1$),
the matrix entry is $p_\beta^\alpha z_{\beta,j}^b$. Left-multiplying by
$\operatorname{diag}(V_\beta^{-1})_\beta$ where
$V_\beta=(z_{\beta,j}^b)_{0\le j,b\le e}$ is the invertible Vandermonde matrix
on block $\beta$ yields the Kronecker product $A\otimes I_{e+1}$, hence
\[
  |\widetilde{\Delta}(\mathbf{y})|
  =|\det A|^{e+1}\prod_{\beta\in\mathcal{A}_{m,d}}|\det V_\beta|>0.
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:aqft}}
By the Baire Category Theorem and Lemma~\ref{lem:E-closed}, it suffices to show
that $\EE_{m,d,e}$ has empty interior in $\B$. Suppose for contradiction that
$B(A_0,\varepsilon)\subset\EE_{m,d,e}$ for some $A_0\in\B$ and $\varepsilon>0$.
Fix $K=|\II_{m,d,e}|$, $N=(m+1)K$, and pairwise distinct points
$z_1,\dots,z_K\in(-\infty,0)$. For $\psi\in\HH$, put
$g_\psi(z):=\langle\psi,(P^2-z)^{-1}\psi\rangle$ and
$\Delta(\psi):=\widetilde{\Delta}\bigl((g_\psi^{(k)}(z_\ell))_{\ell,k}\bigr)$.
For every $A\in B(A_0,\varepsilon)$, the annihilating vector $c\in S_{m,d,e}$
forces $\Delta(\iota(A))=0$.

Pick $N$ pairwise distinct points $s_1<\lambda_1<\dots<\lambda_N<s_2$ in $I$,
and let $\delta_0>0$ be small enough that the open intervals
$J_r(\delta):=(\lambda_r-\delta,\lambda_r+\delta)$ ($1\le r\le N$) are pairwise
disjoint inside $I$ for all $\delta\in(0,\delta_0]$. Fix $\delta\in(0,\delta_0]$.
Because $\HH_0$ reduces $P^2$ ($E_{P^2}(J_r(\delta))\HH_0\subseteq\HH_0$) and
$E_{P^2}(J_r(\delta))|_{\HH_0}\ne 0$, we have
$\Ran E_{P^2}(J_r(\delta))\cap\HH_0\ne\{0\}$, so we may choose unit vectors
$u_r^{(\delta)}\in\Ran E_{P^2}(J_r(\delta))\cap\HH_0$ ($1\le r\le N$). By
disjointness of $J_1(\delta),\dots,J_N(\delta)$,
$\langle u_r^{(\delta)},(P^2-z)^{-(k+1)}u_s^{(\delta)}\rangle=0$ for $r\ne s$.

For arbitrary $B_1,\dots,B_N\in\B$ (setting $B_0:=A_0$) and \emph{real}
parameters $(t_0,t_1,\dots,t_N)\in\R^{N+1}$, consider
\[
  F(t_0,t_1,\dots,t_N):=\Delta\!\left(t_0\iota(A_0)+\sum_{r=1}^{N}t_r\iota(B_r)\right).
\]
For each $z_\ell<0$ and $k\ge 0$, the bounded operator
$T_{\ell,k}:=(P^2-z_\ell)^{-(k+1)}$ is self-adjoint, so for real
$(t_0,\dots,t_N)$ the derivative entry
\[
  g_{\sum t_r\iota(B_r)}^{(k)}(z_\ell)
  =k!\left[\sum_{r=0}^{N}t_r^2\langle\iota(B_r),T_{\ell,k}\iota(B_r)\rangle
   +2\sum_{0\le r<s\le N}t_r t_s\Rea\langle\iota(B_r),T_{\ell,k}\iota(B_s)\rangle\right]
\]
is a real-valued homogeneous quadratic polynomial in $(t_0,\dots,t_N)$ even
when individual cross inner products are complex. Hence $F$ is a polynomial on
$\R^{N+1}$ vanishing on an open neighborhood of $(1,0,\dots,0)$, so
$F\equiv 0$ on $\R^{N+1}$. Setting $t_0=0$ gives
$\Delta\bigl(\sum_{r=1}^N t_r\iota(B_r)\bigr)=0$ for all
$(t_1,\dots,t_N)\in\R^N$ and all $B_1,\dots,B_N\in\B$.

By density of $\iota(\B)$ in $\HH_0$ and continuity of $\Delta:\HH\to\C$,
letting $\iota(B_r)\to u_r^{(\delta)}$ gives
$\Delta\bigl(\sum_{r=1}^N t_r u_r^{(\delta)}\bigr)=0$ for all
$(t_1,\dots,t_N)\in\R^N$. Setting $w_r:=t_r^2>0$ and using pairwise spectral
orthogonality,
\[
  g_{\sum t_r u_r^{(\delta)}}^{(k)}(z_\ell)
  =k!\sum_{r=1}^{N}w_r\int_{[0,\infty)}\frac{\dd\nu_r^{(\delta)}(s)}{(s-z_\ell)^{k+1}},
\]
where $\nu_r^{(\delta)}:=\langle u_r^{(\delta)},E_{P^2}(\cdot)u_r^{(\delta)}\rangle$
is a probability measure assigning full measure to $J_r(\delta)$. For every
bounded continuous function $h$,
$\bigl|\int h\dd\nu_r^{(\delta)}-h(\lambda_r)\bigr|\le\sup_{|s-\lambda_r|\le\delta}|h(s)-h(\lambda_r)|\to 0$
as $\delta\to 0^+$ (uniformly over all choices of unit vectors $u_r^{(\delta)}$).
Letting $\delta\to 0^+$ at fixed $w\in\R_{>0}^N$ and using continuity of
$\widetilde{\Delta}$ gives $\widetilde{\Delta}(\Phi w)=0$ for every
$w\in\R_{>0}^N$, where $\Phi$ is the confluent Cauchy matrix of
Lemma~\ref{lem:confluent-cauchy}. Thus the polynomial $\widetilde{\Delta}$
vanishes on the nonempty open cone $U=\Phi(\R_{>0}^N)\subset\R^{(m+1)K}$,
hence vanishes identically, contradicting Lemma~\ref{lem:kronecker-det}.
Therefore each $\EE_{m,d,e}$ is nowhere dense, and $\B_{\mathrm{DT}}$ is
comeager in $\B$. \qed

\subsection{Exact Negative Controls: Bounded Vacuum, Free Smeared Field, and Critical Scaling}

\begin{proposition}[Contrasting Rational and Algebraic Controls]\label{prop:aqft-controls}
\leavevmode
\begin{enumerate}
\item \textup{(Free massive scalar theory: bounded vacuum and smeared one-particle field.)}
  In the free massive scalar theory of mass $m>0$ in dimension $d\ge 2$, the
  local von Neumann net $\A(\OO)$ satisfies Reeh--Schlieder~\cite{haag} and
  contains the continuous two-particle mass-squared spectrum $[4m^2,\infty)$,
  so Theorem~\ref{thm:aqft} applies and generic $A\in\A(\OO)$ have
  D-transcendental resolvents $G_A(z)$. Nevertheless, universal differential
  transcendence fails both inside $\A(\OO)$ and for elementary fields:
  \begin{itemize}
  \item For the bounded local identity $A=\mathbf{1}\in\A(\OO)$,
    $P^2\Omega=0$ gives the rational vacuum resolvent
    $G_{\mathbf{1}}(z)=-1/z$.
  \item For any real test function $f\in C_c^\infty(\OO)$ with
    $\phi(f)\Omega\ne 0$, the smeared field $\phi(f)$ is an unbounded operator
    affiliated with $\A(\OO)$, and the normalized one-particle state
    $\psi_f:=\phi(f)\Omega/\|\phi(f)\Omega\|$ satisfies $P^2\psi_f=m^2\psi_f$
    and has the rational resolvent $G_{\psi_f}(z)=(m^2-z)^{-1}$, obeying
    $(m^2-z)G_{\psi_f}(z)-1=0$.
  \end{itemize}
\item \textup{(Critical-isotherm 2D Ising magnetic scaling susceptibility.)}
  Along the critical isotherm $T=T_c$ ($K=K_c$), exact continuum magnetic
  scaling covariance together with the rigorous critical magnetization theorem
  of Camia, Jiang, and Newman~\cite{cjn17,cjn21} (which underpins the
  conjectured integrable $E_8$ massive scaling-field interpretation of
  Zamolodchikov~\cite{zamo89}) yields $M_{\mathrm{sc}}(h)=B\operatorname{sgn}(h)|h|^{1/15}$
  ($B>0$), whose derivative (also matching the lattice $h\to 0$ asymptotic by
  GHS concavity~\cite{ghs1970}) is the scaling susceptibility
  \[
    \chi_{\mathrm{sc}}(h)=\frac{B}{15}\,|h|^{-14/15}
    \qquad (h\in\R\setminus\{0\}).
  \]
  For both signs of $h\ne 0$, $\chi_{\mathrm{sc}}(h)$ is \emph{algebraic}
  (satisfying the order-$0$ polynomial identity $h^{14}\chi_{\mathrm{sc}}^{15}=(B/15)^{15}$)
  and obeys the first-order linear ODE $15h\chi_{\mathrm{sc}}'+14\chi_{\mathrm{sc}}=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
In Part~(1), Fock space splits as $\HH=\bigoplus_{n\ge 0}\HH_n$, with
$\HH_0=\C\Omega$ ($P^2=0$), $\HH_1$ carrying point spectrum $\{m^2\}$, and
$\HH_2$ carrying continuous $P^2$-spectrum $[4m^2,\infty)$; since
$\phi(f)\Omega\in\HH_1$, $G_{\psi_f}(z)=(m^2-z)^{-1}$, while
$G_{\mathbf{1}}(z)=-1/z$. Part~(2) is immediate by algebraic raising to the
$15$-th power and differentiation for both $h>0$ and $h<0$.
\end{proof}

Proposition~\ref{prop:aqft-controls}(1) clarifies precisely why general AQFT
axioms cannot rule out rationality for a distinguished elementary field, while
Proposition~\ref{prop:aqft-controls}(2) contrasts the temperature-direction
differential transcendence of Theorem~\ref{thm:ising} with the algebraic
critical-isotherm field restriction $h\mapsto\chi_{\mathrm{sc}}(h)$.

\section{Open Problems}\label{sec:open}

\begin{openproblem}[Symmetric F-Model Free Energy $f(1,1,c)$]\label{prob:fmodel}
Theorem~\ref{thm:6v} classifies $f(a,b,c)$ in the spectral parameter at every
fixed $\Delta<1$. Along the symmetric antiferroelectric line $a=b=1$,
$c=2\cosh(\zeta/2)>2$ ($p:=e^{-\zeta}\in(0,1)$), setting $u=\zeta/2$
in~\eqref{eq:6v-fe-m} gives
\[
  p\frac{\dd}{\dd p}f(1,1,c)=-\frac{1}{2}-\frac{p}{1-p}
  +2\sum_{k=0}^{\infty}(-1)^k\frac{(2k+1)p^{2k+1}}{1-p^{2k+1}},
\]
whose nontrivial piece $2\sum_{n\ge 1}(\sum_{d\mid n}\chi_{-4}(d)d)p^n$ is a
wrong-parity weight-$2$ Lambert series for the odd character $\chi_{-4}$.
Determine whether $c\mapsto f(1,1,c)$ is differentially transcendental over
$\FDA(c)$.
\end{openproblem}

\begin{openproblem}[Fixed Physical Field $h\ne 0$ at Rational Ratios $a=|h|/(2J)\in\Q_{>0}$]\label{prob:rat-a}
Theorem~\ref{thm:ising}(1) resolves every irrational ratio $a=|h|/(2J)\notin\Q$.
When $a=p_0/q_0\in\Q_{>0}$ ($\gcd(p_0,q_0)=1$), $u=w^{q_0}$ and $z=w^{p_0}$
collapse $\Phi(u,u^a)$ to a univariate series in $w=e^{-4\beta J/q_0}$, where
other positive-integer pairs $(m,n)=(2r+p_0 k,r^2-q_0 k)$ inside the
isoperimetric support ($1\le n\le\lfloor m^2/4\rfloor$) can collide with the
$r\times r$ square at total exponent $2q_0 r+p_0 r^2$, blocking the
irrational-exponent lifting step. Determine whether $p$, $M$, and $\chi$ remain
differentially transcendental along every rational physical ray $a\in\Q_{>0}$.
\end{openproblem}

\begin{openproblem}[Elementary Field Resolvent in Constructive $\phi^4_2$]\label{prob:phi4}
For weakly coupled constructive $\phi^4_2$ at coupling $0<\lambda<\lambda_0$
and physical mass $m>0$, let $\rho_\phi(\dd s)=\delta_{m^2}(\dd s)+\rho_{\mathrm{cont}}(\dd s)$
be the normalized K\"all\'en--Lehmann spectral measure of the elementary scalar
field $\phi$ (so $\int\frac{\dd\rho_\phi(s)}{1+s}<\infty$, defining the
unsubtracted invariant resolvent $G_\phi(z)=\int_0^\infty\frac{\dd\rho_\phi(s)}{s-z}$
on $\C\setminus[m^2,\infty)$). Prove or disprove that $G_\phi(z)$ is
differentially transcendental over $\FDA(\C\setminus[m^2,\infty))$.
\end{openproblem}

\paragraph{Acknowledgments.}
The author acknowledges the use of AI assistance for finite symbolic,
coefficient, and numerical consistency scripts, adversarial proof review, and
manuscript drafting; all mathematical statements and proofs are the
responsibility of the author.


\end{document}